\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}

\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\newcounter{record}
\theoremstyle{plain}
\newtheorem{recordtheorem}[record]{Theorem}
\newtheorem{recordlemma}[record]{Lemma}
\newtheorem{recordcorollary}[record]{Corollary}
\AtBeginEnvironment{recordtheorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{recordlemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{recordcorollary}{\Needspace{4\baselineskip}}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Exact hypergraph entropies and simultaneous entanglement of assistance}}
\title[Stabilizer entropies and assistance]{Exact hypergraph entropies and simultaneous entanglement of assistance}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every integral hypergraph with $k$ terminals has a pure stabilizer realization of all minimum cuts in the minimum local dimensions for every prime power $q\ge2^{k-1}-1$. For a field-linear stabilizer state, one fixed measurement basis per helping site attains any $q$ separation requests at every outcome. For $q+1$ requests even unrestricted rank-one projections can fail.

We construct exposed rays whose exact positive quantum scales in base $p$ are all integers from a prescribed $r\ge4$ onwards. Among $m$ requests admitting a lossless orthonormal basis, the worst optimal loss under stabilizer measurement is $\Theta_p(\sqrt{\log_p m})$, or $\Theta_p(\sqrt N)$ in the number of elementary systems. Distinguishing a lossless stabilizer basis from constant mean loss for every vector is NP-hard. At the first impossible request count our example has optimal mean entropy loss asymptotic to $1/q$ in base $q$.
\end{abstract}
\maketitle
The two field sizes are related by a counting identity. The $2^k-2$ nonconstant terminal labellings come in complementary pairs, hence specify $2^{k-1}-1$ requests. The obstruction for $q+1$ requests concerns a prescribed resource. It does not give the least field size when the state itself can be chosen.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part-Hypergraph-States]{Exact stabilizer entropies for integral hypergraph cuts} & \pageref{part-Hypergraph-States}\\
II. & \hyperref[part-Rainbow-cycles]{Rainbow cycles and fixed points in graph covers} & \pageref{part-Rainbow-cycles}\\
III. & \hyperref[part-Hypergraph-dimensions]{Large local dimensions for integral hypergraph cuts} & \pageref{part-Hypergraph-dimensions}\\
IV. & \hyperref[part-Simultaneous-assistance]{Simultaneous entanglement of assistance for stabilizer states} & \pageref{part-Simultaneous-assistance}\\
V. & \hyperref[part-Attainable-scales]{Exact scales on exposed quantum entropy rays} & \pageref{part-Attainable-scales}\\
VI. & \hyperref[part-Stabilizer-loss]{The cost of stabilizer measurements in simultaneous entanglement of assistance} & \pageref{part-Stabilizer-loss}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\Needspace{14\baselineskip}
\begingroup
\def\theHsection{I.\arabic{section}}
\def\theHmaintheorem{I.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{I.\arabic{figure}}
\def\theHtable{I.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{I.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{I. Exact stabilizer entropies for integral hypergraph cuts}{chapterI}
\phantomsection\label{part-Hypergraph-States}
\markboth{Eren Ercan}{Part I}
\begin{center}
{\scshape Part I}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Exact stabilizer entropies for integral hypergraph cuts\end{minipage}
\end{center}

\newcommand{\pglink}[1]{\hyperref[Hypergraph-States:#1]{p.~\pageref*{Hypergraph-States:#1}}}
\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}

\section{A finite state for all cuts}

In a finite hypergraph, a hyperedge pays its weight once when it meets both sides of a cut. Weights are nonnegative integers. Fix $k\ge2$ labelled terminals. For disjoint nonempty terminal sets $A,B$, let $f(A:B)$ be the minimum cost of placing $A$ and $B$ on opposite sides, with all other vertices free. Write $f(A)=f(A:\overline A)$ and $b_i=f(\{i\})$. We use $f(\varnothing)=f([k])=0$.

\begin{maintheorem}\label{Hypergraph-States:states}
For every prime power $q\ge 2^{k-1}-1$ there is a pure stabilizer state on $k$ parties with local dimensions $q^{b_i}$ such that for every $A$ its reduced density matrix has $q^{f(A)}$ equal nonzero eigenvalues. In particular, all its R\'enyi entropies, including the von Neumann entropy, equal $f(A)\log q$.
\end{maintheorem}

Walter and Witteveen \cite[Theorem 1 and Lemma 3]{ww} proved inclusion in the stabilizer cone. Their simultaneous approximation also gives exact attainment for each fixed integral hypergraph over sufficiently large primes, since a normalized stabilizer deficit below one is zero. Here a field chosen solely from the terminal count works for every integral network. In particular, for every prime $p$ and every integer $l$ with $p^l\ge 2^{k-1}-1$, the entropy vector $l f$ is attained in units of $\log p$ by a state of $p$-dimensional systems. One may take $l=k-1$ for qubits. For a rational hypergraph first clear a common denominator. No limiting operation is needed. The singleton dimensions are minimal since entropy is bounded by the logarithm of dimension.

\begin{maintheorem}\label{Hypergraph-States:free}
Let $\mathcal P$ be any $m$ unordered pairs $\{A,B\}$ of disjoint nonempty terminal sets. For every prime power $q\ge m$ a single state on the same local dimensions has the following property. For each pair, measure all parties outside $A\cup B$ in their computational bases. For every outcome the remaining pure state has Schmidt rank $q^{f(A:B)}$ with equal nonzero Schmidt coefficients. All outcomes have positive probability. In particular all pairs can be treated at once with
\[
                    m=(3^k-2^{k+1}+1)/2 .
\]
\end{maintheorem}

\begin{center}\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
\hyperref[Hypergraph-States:states]{Bipartitions}&Local dimensions attain the singleton lower bounds simultaneously.&\pglink{pf:states}\\
\hyperref[Hypergraph-States:free]{Free terminals}&One product measurement basis works for every requested pair.&\pglink{pf:free}\\
\hyperref[Hypergraph-States:paths]{Paths}&Each unit of hyperedge capacity becomes a single vertex in a path problem.&\pglink{pf:paths}\\
\hyperref[Hypergraph-States:matrix]{Matrix ranks}&One symmetric matrix realizes every requested linkage number, in arbitrary characteristic.&\pglink{pf:matrix}\\
\hyperref[Hypergraph-States:choose]{Field size}&A common specialization follows by retaining separate witnesses while fixing one variable at a time.&\pglink{pf:choose}\\
\hyperref[Hypergraph-States:entropy]{Reduced spectra}&An additive character converts matrix rank to a flat Schmidt spectrum.&\pglink{pf:entropy}\\
\bottomrule
\end{tabularx}\end{center}

There are $3^k$ ordered assignments of terminals to $A,B$ or the measured set. Excluding either set empty and dividing by two gives the stated count. For $q>m+1$ the first proof gives a symmetric matrix with row blocks of sizes $b_i$. For a requested pair, the submatrix on those two sets of blocks has rank $f(A:B)$ over the chosen field. A second argument by local measurements reaches $q\ge m$ and gives a deterministic protocol from one shared state per unit hyperedge.

The relation between generic symmetric matrix ranks and path separation has a classical Gaussian counterpart in Sullivant, Talaska and Draisma \cite[Theorem 2.15]{std}. We need one specialization over a prescribed finite field for many pairs. The individual degrees of the determinants will suffice even when the matrix order is much larger than the field.

\section{From hyperedges to paths}

Replace each hyperedge of weight $w$ by $w$ unit copies. At old terminal $i$ attach a fresh terminal by $b_i$ parallel unit edges and regard every old terminal as internal. The new terminals inherit the old labels.

\begin{lemma}\label{Hypergraph-States:paths}
This operation preserves all values $f(A:B)$. Form the intersection graph whose vertices are the unit edges and hyperedges and whose adjacencies mean that the two units share a vertex. Call the new pendant units ports, partitioned into sets $P_i$ according to their terminal. Put $P_A=\bigcup_{i\in A}P_i$. Then $f(A:B)$ equals the largest number of mutually vertex-disjoint paths from $P_A$ to $P_B$ whose internal vertices are all nonports.
\end{lemma}
\begin{proof}\phantomsection\label{Hypergraph-States:pf:paths}
For a full terminal partition, assigning each old terminal its specified side gives the old cost. Conversely if old terminals differ from their prescribed sides on $D$, the penalty on the new edges is $\sum_{i\in D} b_i$. Take a symmetric difference of the old shore with one old singleton minimum shore per element of $D$. The resulting shore corrects those terminals and increases cost by at most the penalty. Indeed a hyperedge split by a symmetric difference was split by some constituent. Minimize over placements of the free terminals to get the same equality for partial partitions.

Removing the unit hyperedges of a cut disconnects the two terminal sets. Conversely after any disconnecting removal one may take the union of components reachable from the first set, paying at most the number removed. A connecting chain of surviving units is precisely a path between surviving ports of the two sets in the intersection graph. A port used internally can be bypassed, since all neighbours of that port share the old terminal. Thus the minimum number of vertex deletions separating the two port sets, allowing endpoint deletion, is the desired cut. Unit vertex capacities give this many vertex-disjoint paths by integral max-flow min-cut, splitting each vertex into an input and output. Bypassing internal ports preserves disjointness.
\end{proof}

\section{One matrix for many ranks}
Let $P$ be a set of ports of an arbitrary finite graph, and $I$ the remaining vertices. For disjoint $S,T\subseteq P$ write $\kappa(S,T)$ for the largest number of vertex-disjoint paths between them with interiors in $I$.

\begin{theorem}\label{Hypergraph-States:matrix}
Over every field with more than $m+1$ elements there is a symmetric matrix $K$ on $P$ with
\[
                   \operatorname{rank} K[S,T]=\kappa(S,T)
\]
for any $m$ prescribed pairs $(S,T)$ simultaneously. Its diagonal may be set to zero. The construction takes polynomially many field operations in the graph size and $m$, given $m+2$ distinct field elements including zero and one.
\end{theorem}

Take a symmetric matrix $M$ supported on the edges and diagonal, with $M[I,I]$ invertible. Write
\[
             K=M[P,P]-M[P,I]M[I,I]^{-1}M[I,P].
\]
For equal-size $S'\subseteq S$, $T'\subseteq T$, put the $I$ indices first in the row and column lists. Elimination gives
\begin{equation}\label{Hypergraph-States:det}
 \det M[I\cup S',I\cup T']=\det M[I,I]\det K[S',T'].
\end{equation}
Use determinant one for an empty square matrix.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\fill[MidnightBlue!5] (0,0) rectangle (7.23,4.35);
\fill[BurntOrange!8] (7.4,0) rectangle (14.62,4.35);
\node[MidnightBlue] at (3.61,3.95){\textbf{A term of the determinant}};
\foreach \x/\y/\txt in {.7/2.9/{S'},3.6/2.9/{I},6.51/2.9/{T'}}{\node at (\x,\y){$\txt$};}
\foreach \x/\y in {.7/2.35,.7/1,6.51/2.35,6.51/1}{\fill[BrickRed] (\x,\y) circle (2.7pt);}
\foreach \x/\y in {2.12/2.35,3.61/2.35,5.1/2.35,3.61/1,2.15/1.64,5.08/1.64}{\fill[MidnightBlue] (\x,\y) circle (2.3pt);}
\foreach \x/\y in {.7/2.12,2.12/3.61,3.61/5.1,5.1/6.51}{\draw[->,thick,shorten >=3pt,shorten <=3pt] (\x,2.35)--(\y,2.35);}
\foreach \x/\y in {.7/3.61,3.61/6.51}{\draw[->,thick,shorten >=3pt,shorten <=3pt] (\x,1)--(\y,1);}
\foreach \x in {2.15,5.08}{\draw[->,MidnightBlue] (\x,1.64) .. controls +(0.54,.58) and +(-.54,.58) .. (\x,1.64);}
\node at (3.61,.37){paths and unused internal vertices};
\node[MidnightBlue] at (11,3.95){\textbf{One variable at a time}};
\foreach \y/\lab in {2.95/1,2.15/2,1.35/3}{
\node at (8.14,\y){$D_{\lab}$};
\foreach \x in {9.15,10.2,11.25,12.3,13.35}{\draw[gray] (\x,\y) circle (2.35pt);}}
\foreach \x/\y in {10.2/2.95,12.3/2.15,9.15/1.35}{\draw[BrickRed,thick] (\x-.1,\y-.1)--(\x+.1,\y+.1) (\x-.1,\y+.1)--(\x+.1,\y-.1);}
\draw[MidnightBlue,thick,rounded corners=2pt] (11,.98) rectangle (11.5,3.32);
\node at (11,.48){one column avoids all forbidden values};
\end{tikzpicture}
\caption{On the left each source has an outgoing arrow, each sink an incoming arrow, and every internal vertex has one of each. On the right each determinant is evaluated using its own witness for all variables still free. The next scalar is shared across the witnesses.}
\end{figure}

\begin{lemma}\label{Hypergraph-States:choose}
Suppose $s$ polynomials in common variables have degree at most one in each variable separately. Given one nonvanishing assignment for each polynomial, one can find a common nonvanishing assignment using a palette of $s+1$ distinct field elements.
\end{lemma}
\begin{proof}\phantomsection\label{Hypergraph-States:pf:choose}
Fix variables one at a time. For each polynomial keep its own witness on the unset variables. With the other entries of this witness fixed, the polynomial in the current variable has at most one forbidden value because it is affine and nonzero at its witness. Choose a common allowed value, replace the corresponding entry in every witness and proceed. This uses at most $s(s+1)$ evaluations per variable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Hypergraph-States:matrix}]\phantomsection\label{Hypergraph-States:pf:matrix}
A nonzero term on the left of \eqref{Hypergraph-States:det} is a bijection from $I\cup S'$ to $I\cup T'$ following edges or loops. Its directed arcs give disjoint paths from $S'$ to $T'$ and cycles in $I$. Hence every supported $M$ with invertible internal block gives the required rank upper bounds.

For a lower bound on a given pair, choose a maximum path family and take $S',T'$ to be its ends. Use entry one on the path edges in both orientations and diagonal one at each unused internal vertex, all other entries zero. The left determinant in \eqref{Hypergraph-States:det} is a unit. Starting at a source forces each successor on its path since the preceding column is either absent or already occupied. The unused vertices have only their loops. This is a witness for the bordered determinant alone. Invertibility of the internal block has its own witness, the identity.

Parameterize $M$ by one coefficient on each of the rank-one matrices
\[
                  e_i e_i^\top,\qquad
             (e_i+e_j)(e_i+e_j)^\top\quad (ij\text{ an edge}).
\]
These span all permitted matrices because the diagonal can be corrected independently. Each square minor is affine in each coefficient since two columns from the same rank-one summand are dependent. Apply Lemma~\ref{Hypergraph-States:choose} to the internal determinant and the $m$ chosen bordered determinants. This gives all lower bounds at once by \eqref{Hypergraph-States:det}, in every characteristic. The diagonal of $K$ plays no role. Path search and determinant evaluation give the operation count.
\end{proof}

\section{A state with flat reduced spectra}
Fix a nontrivial additive character $\chi$ of $\FF_q$, where $q$ is a prime power. Use one $q$-level system per port with basis indexed by $\FF_q$. Fix any ordering of the ports and define
\begin{equation}\label{Hypergraph-States:state}
    |\psi_K\rangle=q^{-|P|/2}
        \sum_{x\in\FF_q^P}\chi\left(\sum_{i<j}K_{ij}x_i x_j\right)|x\rangle .
\end{equation}

\begin{lemma}\label{Hypergraph-States:entropy}
For any symmetric $K$ with zero diagonal, \eqref{Hypergraph-States:state} is a stabilizer state. After measuring the ports outside $S\cup T$ in the displayed basis, the normalized state on the disjoint blocks $S,T$ has $q^{\operatorname{rank}K[S,T]}$ equal nonzero squared Schmidt coefficients for every outcome.
\end{lemma}
\begin{proof}\phantomsection\label{Hypergraph-States:pf:entropy}
Write $Q(x)$ for the phase polynomial. Translation by $u$ changes $Q(x)$ by $Q(u)+u^\top Kx$, a constant plus a linear form. Conjugating the translations by the diagonal phase gate thus gives commuting Pauli operators fixing \eqref{Hypergraph-States:state}. Their joint fixed space is one-dimensional because the translations alone fix just the constant vectors. For $q=p^l$ use an $\FF_p$-basis to identify translations and linear character phases with the Pauli operators on $l$ systems of dimension $p$ per port. The sum over $i<j$ in \eqref{Hypergraph-States:state} avoids division by two.

All outcomes are equiprobable. Conditioning on any one gives only additional constant and linear phase terms on the remaining labels. Remove these and all within-block phases by local unitaries on the two blocks. The remaining amplitudes are proportional to $\chi(x_S^\top K[S,T] x_T)$. Two rows are identical if their labels give the same linear form on $T$ and orthogonal otherwise, by character orthogonality. The $q^{\operatorname{rank}K[S,T]}$ distinct rows have equal multiplicities and equal norms. This proves the assertion.
\end{proof}

\begin{proof}[Matrix construction for $q>m+1$]
Use Lemma~\ref{Hypergraph-States:paths} followed by Theorem~\ref{Hypergraph-States:matrix} with $S=P_A$ and $T=P_B$ for every requested pair. Apply Lemma~\ref{Hypergraph-States:entropy} and group ports by terminal. The graph for the matrix construction can be large when capacities are in binary. The construction is polynomial in the expanded graph size and the number of requests.
\end{proof}
\section{Local measurements over the smaller fields}
\begin{proof}[Proof of Theorem~\ref{Hypergraph-States:free} for $q\ge m$]\phantomsection\label{Hypergraph-States:pf:free}
Start with a field-linear pure stabilizer state on a set of sites. A request specifies disjoint, nonempty sets of sites $A,B$. Its value is the minimum base-$q$ entropy $s(X)$ over shores $X$ containing $A$ and avoiding $B$. We first show that one basis per site, fixed for the whole list, attains the requested value on measuring each site outside $A\cup B$ separately. Such a site is called a helper for that request.

For $d_{v}$ systems at a site $v$ let $W_{v}$ be the standard alternating space of dimension $2d_{v}$ over the field. For $X$ a set of sites write $W_X$ for the direct sum and $d_X$ for the sum of system counts. The stabilizer has Lagrangian label space $L$, a totally isotropic subspace of dimension equal to the total system count. One Pauli label $(a,b)$ acts by translation by $a$ and multiplication by a character $\chi (b\cdot x)$ up to a scalar. Use a nontrivial additive character. Commuting with an entire field line is equivalent to field symplectic orthogonality by nondegeneracy of the trace pairing.

The only label of nonzero trace is zero. Choose phases on an additive basis of the commuting labels so the generators have prime order, and extend by products. Averaging the group gives a projector. After tracing out the complement of $X$ only labels supported on $X$ survive. Hence the reduced state is flat and
\[
s(X)=d_X-\dim(L\cap W_X).
\]
The function is symmetric by purity and submodular by the dimension formula. Different phase characters on a given $L$ differ by Pauli conjugation since the symplectic trace pairing is nondegenerate.

At helper $v$ measure the commuting Paulis of a line $\ell$ with generator $z$ in $W_{v}$. If $z$ does not belong to $L$, the $q$ outcomes are equiprobable by the trace rule. The surviving labels on the remaining systems are
\[
L'=\big((L\cap\ell^\perp)+\ell\big)/\ell\quad\text{in }\ell^\perp/\ell .
\]
Indeed the old stabilizers commuting with the measured line survive, together with that line. This space is maximal since $L$ is its own symplectic orthogonal. Completing $z$ to a symplectic basis at $v$ identifies the quotient with one fewer local system. The remaining symplectic pairs act as Paulis in each eigenspace, by translating a joint eigenvector through all other eigenvalues.

For any shore $X$ excluding the helper define the projection
\[
P_X=\pi_v(L\cap W_{X\cup\{v\}}),\qquad \dim P_X=d_v+s(X)-s(X\cup\{v\}).
\]
These spaces increase with $X$ and contain all purely local stabilizer labels at $v$. If $z$ is not a local stabilizer, then
\[
s'(X)=s(X)-{\bf1}_{\{z\in P_X\}}.
\]
Indeed old labels which become supported on $X$ have restriction at $v$ in $\ell$ and support contained in $X$ together with $v$. They automatically commute with $\ell$ and project injectively modulo $\ell$. Thus at most one unit is lost and cuts with positive integral slack are harmless.

\par\smallskip\noindent\emph{Excluded subspaces.} Each request excludes at most two subspaces in dimension $2d_{v}$, each of dimension at most $d_{v}$. When both occur they are symplectically orthogonal to one another.

Orient each minimum cut so its displayed shore excludes $v$. The shore may contain $A$ or $B$. In each nonempty family the union $X$ is minimizing by submodularity. Its $P_X$ covers the forbidden subspaces for that family. The dimension bound follows because adding the helper cannot improve a minimum.

If both unions $X,Y$ occur, their differences $X_{0} = X\setminus Y$ and $Y_{0} = Y\setminus X$ are minimizing by posimodularity, which follows from submodularity and symmetry. Submodularity on $X$ and $X_{0}$ together with $v$ gives the first inequality below, while posimodularity on $X$ together with $v$ and $Y$ gives the second.
\[
s(X\cup\{v\})\le s(X_0\cup\{v\}),\qquad s(X\cup\{v\})\ge s(X_0\cup\{v\}).
\]
The projection formula and inclusion imply $P_X=P_{X_0}$. Likewise $P_Y=P_{Y_0}$. Stabilizers supported on the two reduced shores together with $v$ meet only at $v$. Their projections are orthogonal by isotropy. This proves the assertion.

Both orientations matter. With independent Bell pairs joining $A$ to the first system of $v$ and $B$ to the second, the two spaces are complementary symplectic planes. Counting only one orientation would miss forbidden measurements.

\par\smallskip\noindent\emph{Choosing the lines.}
Process sites in a fixed order. Maintain a label space for each request, reducing it at a site only if that site helps the request. The current local symplectic space at the site is identical for all requests in which it helps. At $d = 1$ two orthogonal lines in a symplectic plane coincide. At most $q$ out of $q+1$ lines are forbidden. At $d \ge  2$ the number of excluded nonzero vectors is at most
\[
2q(q^d-1)<q^{2d}-1.
\]
Choose a line outside the union. It avoids every local stabilizer in the relevant requests and preserves each minimum. Continue until the site has no systems left. Successive quotient lines lift to one maximal commuting space in the original site, giving a single basis. Unused sites take arbitrary bases. Every measurement outcome is equiprobable and the label space after each step is independent of it. Finally there is only one cut between the two surviving blocks. The entropy formula and the Pauli character argument give the required flat spectrum, with outcomes differing by local Paulis.

\par\smallskip\noindent\emph{Application to the hypergraph.}
Give each unit hyperedge one shared state $q^{-1/2}\sum_{a\in\mathbb F_q}|a,\ldots,a\rangle$. This is a field-linear stabilizer state, since it is fixed by common translations and by phase labels summing to zero. Its entropy across a shore is one precisely when the hyperedge splits. At each terminal prepare $b_i$ Bell pairs locally, setting aside one member of each as the new output block. By the pendant construction in Lemma~\ref{Hypergraph-States:paths} the requested minima on the output blocks are the original cut values. All old sites are common helpers. Measure them first. The outcomes give the same output state up to products of local Paulis, which can be corrected. Each of the remaining measurements is in a fixed stabilizer basis and every outcome occurs. Changing basis once at each output block makes these the computational bases. The protocol is deterministic with classical communication of the corrections.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Hypergraph-States:states}]\phantomsection\label{Hypergraph-States:pf:states}
Use the $2^{k-1}-1$ nontrivial unordered bipartitions. There are no measured ports for these requests. Theorem~\ref{Hypergraph-States:free} gives the required ranks and flat spectra.
\end{proof}

\begin{corollary}\label{Hypergraph-States:record}
Put $B=\sum_i b_i$. A deterministic representation of $O(k(1+B^2))$ bits answers every partial terminal cut query on the integral hypergraph by one matrix rank.
\end{corollary}
\begin{proof}\phantomsection\label{Hypergraph-States:pf:record}
Fix $\FF_{2^{2k}}$ in a prescribed basis, use all pairs and store $K$ and the block sizes. Each matrix entry takes $2k$ bits. Theorem~\ref{Hypergraph-States:matrix} and Lemma~\ref{Hypergraph-States:paths} prove the claim. The encoding algorithm above may use exponentially many requests in $k$. For graphs, Assadi, Khanna, Li and Tannen \cite[Theorem 3]{aklt} obtain an $O(kC^2)$ cut sketch for directed networks with incident capacity $C$ via matching.
\end{proof}

\begin{corollary}\label{Hypergraph-States:rational}
Every rational terminal cut table, and more generally every rational hypergraph terminal table with a real realization, has an integer $d>0$ for which every prime $p$ and every integer $l$ with $p^l\ge 2^{k-1}-1$ admit the exact flat spectra at scale $ld$ in base $p$. One common $d$ works for any finite rational grid of feasible values on one topology.
\end{corollary}
\begin{proof}\phantomsection\label{Hypergraph-States:pf:rational}
Fix an optimal shore at each mask. Prescribing its cost and its optimality imposes finitely many rational linear equalities and inequalities on the weights. A nonempty rational polyhedron contains a rational point. Clear denominators simultaneously, use Theorem~\ref{Hypergraph-States:states} with $q=p^l$ and expand the field over its prime field. Pure local padding equalizes dimensions across the finite family when desired.
\end{proof}

\clearpage
\endgroup
\begingroup
\def\theHsection{II.\arabic{section}}
\def\theHmaintheorem{II.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{II.\arabic{figure}}
\def\theHtable{II.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{II.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{II. Rainbow cycles and fixed points in graph covers}{chapterII}
\phantomsection\label{part-Rainbow-cycles}
\markboth{Eren Ercan}{Part II}
\begin{center}
{\scshape Part II}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Rainbow cycles and fixed points in graph covers\end{minipage}
\end{center}

\section{A vertex-colouring theorem}
A proper vertex colouring is locally injective when the neighbours of any one vertex have distinct colours. A cycle is rainbow if its vertices have distinct colours, counting the starting point once.

\begin{recordtheorem}\label{Rainbow-cycles:statement1}
A simple graph of order $N$ with a proper locally injective colouring and no rainbow cycle has average degree at most
\[
C\log(2N)\big(\log\log(4N)\big)^2.
\]
\end{recordtheorem}
\begin{recordcorollary}\label{Rainbow-cycles:statement2}
Suppose a bijection on $b$ letters is assigned to each edge of the complete bipartite graph $K_{n,n}$, read backwards by the inverse. If the composite around every simple cycle has no fixed point, then $\log (2b) \ge  c n/\log ^{2}(2n)$.
\end{recordcorollary}

The edge-colour antecedent is \href{https://arxiv.org/pdf/2611.05034}{Lin, Section 2, arXiv:2611.05034}. We use the same random reachability derivative. In a vertex colouring one newly permitted colour can allow many edges from each vertex of that colour. The proof takes logarithms after deleting a varying number of the largest endpoint classes. This controls concentrations that prevent the direct edge-colour estimate.

\section{Expansion and reachability}\label{argument:Rainbow-cycles:statement1}
Write $d$ for the average degree and suppose it is large. Put $D = \lceil d\rceil$. Split each vertex into copies of the same colour by partitioning its incident edges into groups of size at most $D$. This takes at most $2N$ vertices by the sum of degrees. The neighbourhood condition is preserved, and a rainbow cycle still projects to a rainbow cycle. Take a bipartite subgraph with at least half the edges. Among its subgraphs of order at least two choose $J$ maximizing average degree divided by logarithm of order. Write $m$ for its order, $a$ for its average degree and $\beta  = a/(2 \log  m)$. Then
\[
\beta\ge d/(8\log(2N)),\qquad |\partial W|\ge\beta |W|\log(m/|W|).
\]
Here the boundary counts edges with one end in $W$. Subtract the bounds on the two induced edge counts from $ma/2$ and use the convention $0 \log  0 = 0$. The minimum degree is at least $a/2$ by taking singletons. We may assume $\beta  \ge  10^{6} \log (2D)$, since otherwise the final bound on $d$ divided by $\log ^{2}(2D)$ follows directly.

Choose a root $x$ of degree at most $m/2$. For a set $A$ of colours let $U$ be the endpoints of rainbow paths from $x$ whose internal colours belong to $A$. Put $R$ equal to the root together with those endpoints of $U$ whose own colour belongs to $A$. Write $u$ and $r$ for their sizes. A nonroot endpoint is a neighbour of some member of $R$, so $u \le  (D+1)r$. These sets increase with $A$.

For each nonnegative integer $s$ let $Z_{s}$ be the mass after deleting the $s$ largest colour classes of $U$. Use any tie-breaking order. If there are fewer classes, delete all of them. Formally, with $\chi$ denoting the colouring,
\[
 Z_s=\min_{|B|\le s}|\{v\in U:\chi(v)\notin B\}|.
\]
For any increasing statistic $g$ of the palette put
\[
T(g)=\sum_b \big(g(A\cup\{b\})-g(A\setminus\{b\})\big).
\]
For a random palette $A_{p}$ with independent inclusion probability $p$, differentiation of the product probabilities gives
\[
\int_0^{1/2}\mathbb E T(g)(A_p)\,dp\le\max g-\min g.
\]
\section{Growth in one range of sizes}
Fix $L \ge  1/8$ with $L \le  \log  m$ and consider palettes with $L \le  \log (m/u) \le  2L$. Put
\[
M=\beta L,\quad h=\lfloor M/16\rfloor,\quad B_0=\frac{me^{-2L}}{16D(D+1)},\quad g(z)=\log(1+z/B_0).
\]
In this notation $M \le  a/2 \le  D$. We prove the pointwise estimate
\[
T(g(r))+\frac1{h+1}\sum_{s=0}^h T(g(Z_s))\ \ge\ c M/\log(2D).
\]
Consider edges $vw$ directed from $U$ to its complement. Discard those going to the root colour. There is at most one per tail. Call a remaining edge blocked when every witnessing path to $v$ uses the colour of $w$. Properness and the root exclusion make this colour internal on every such path. Removing it loses $v$ from $U$, and from $R$ if $v$ belongs to $R$. Otherwise adjoining the colour of $v$ puts $w$ in $U$ by extending a witnessing path. The convention that the endpoint itself needs no permission is essential.

First suppose $Z_{h} < ar/(8D)$. From $R$ at most $hr$ incidences go to the $h$ largest classes in $U$, and at most $D Z_{h}$ go to the others in $U$. After the root-colour exclusion at least $(a/2-h-a/8-1)r \ge  ar/4$ incidences must be blocked since a tail in $R$ can already be used internally. For each removed colour these edges have distinct tails. As $r \ge  2B_{0}$, summing their losses using $g(r)-g(r-z) \ge  z/(B_{0}+r)$ proves the estimate.

In the remaining case $Z_{h} \ge  ar/(8D)$. Therefore every $Z_{s}$ for $s \le  h$ is at least $B_{0}$ and $Z_{0}/Z_{h} \le  8D(D+1)$. These two facts will limit how often deleting a few more colours can remove most of the reachable mass.

\section{Counting heads and tails with different deletions}
Write $T_{s} = T(g(Z_{s}))$. For $s \le  h/2$ call a colour large if adjoining it more than doubles $Z_{s}$. The number $b_{s}$ of such colours is at most $T_{s}/\log (3/2)$, since $Z_{s} \ge  B_{0}$. Remove from $U$ the old largest $s$ classes and all large colours, leaving $W$. Suppose for now $b_{s} \le  h/2$. Then $|W| \ge  Z$ with index $s+b_{s}$. Expansion gives at least $M|W|$ edges leaving $W$. At most $(s+b_{s})|W|$ end in $U$ and at most $|W|$ go to the root colour.

For each colour removed, blocked edges going to that colour from $W$ have distinct tails outside the old largest classes. Keeping the old classes deleted shows the count is bounded by the decrease in $Z_{s}$. Summing and using the logarithmic loss bound gives at most $2Z_{s}T_{s}$ blocked edges.

For the unblocked edges of tail colour $b$ delete heads in the new largest $s$ classes after adjoining $b$. At each tail this discards at most $s$ edges because all departures there use the same new list. For a fixed $b$ remaining heads are distinct by local injectivity at each head. They are new endpoints outside the new deleted classes. Their number is bounded by the increase in $Z_{s}$, because deleting the new largest classes from the old set leaves at least $Z_{s}$. Since $b$ is not large, this increase is at most $3Z_{s}$ times its logarithmic gain. Consequently
\[
\frac M2 Z_{s+b_s}\le 5 Z_s T_s .
\]
In particular, if $T_{s} < M/1000$, then $b_{s} \le  h/2$, $b_{s} > 0$ and $Z$ with index $s+b_{s}$ is at most half of $Z_{s}$. Positivity of $b_{s}$ follows by contradiction from the last inequality and $Z_{s} > 0$.

Let $J_{0} = \lceil \log _{2}(8D(D+1))\rceil +1$. At least a fixed fraction of indices from $0$ through $\lfloor h/2\rfloor$ satisfy $T_{s} \ge  h/(100J_{0})$. Indeed each exception forces a halving within the next $b_{s} \le  3h/(100J_{0})$ steps. Select the first exception, skip its interval up to but excluding the endpoint $s+b_{s}$, and repeat. The selected intervals are disjoint and at most $J_{0}$ are possible by the ratio $Z_{0}/Z_{h}$. Hence the exceptions cover at most $3h/100$ indices. This proves the pointwise estimate.

\section{Integration and the permutation consequence}
The range of each logarithmic statistic is at most $C(L+\log (2D))$. Applying the integral bound, the integral over $p$ from $0$ to one half of the probability of the current size range is at most
\[
\frac{C\log(2D)}{\beta}\left(1+\frac{\log(2D)}{L}\right).
\]
The two reachable sets using complementary palettes intersect only at $x$ and its neighbours. Paths to a common nonadjacent endpoint have disjoint interior palettes and would form a rainbow cycle. Thus at $p = 1/2$ with probability at least $1/2$ we have $u \le  3m/4+1/2 \le  7m/8$. This event is at least as likely at all smaller $p$. Sum the integral bound over dyadic $L$ starting at $1/8$ and ending at the last $L \le  \log  m$. The left sides cover total integral at least $1/4$, since $\log (8/7) > 1/8$. Hence
\[
\beta\le C\log(2D)\big(\log(2+\log m)+\log(2D)\big).
\]
When $d > \log (2N)$, this gives $d \le  C \log (2N) \log ^{2}(2d)$, which implies the theorem by monotonicity of $d/\log ^{2}(2d)$ for large $d$. For smaller $d$ the result is immediate.

\label{argument:Rainbow-cycles:statement2}For Corollary~2 replace each vertex of $K_{n,n}$ by its $b$ letters and join corresponding letters using the given edge bijections. Colour by the original vertex. The graph is $n$-regular, properly and locally injectively coloured, on $2nb$ vertices. A rainbow cycle would give a fixed point around a simple cycle. Apply Theorem~1, separating the case $\log (2nb) \ge  n$ and absorbing the additive $\log  n$ for the other case.

\begin{research}\label{question-1}
Must the number of letters have logarithm at least $c n$? \href{https://cseweb.ucsd.edu/~dakane/zeroCycles.pdf}{Kane, Lovett and Rao, Theorem 1.4} give a linear logarithmic bound when labels are translations in an abelian group. Arbitrary bijections need not commute.
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{III.\arabic{section}}
\def\theHmaintheorem{III.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{III.\arabic{figure}}
\def\theHtable{III.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{III.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{III. Large local dimensions for integral hypergraph cuts}{chapterIII}
\phantomsection\label{part-Hypergraph-dimensions}
\markboth{Eren Ercan}{Part III}
\begin{center}
{\scshape Part III}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Large local dimensions for integral hypergraph cuts\end{minipage}
\end{center}

\section{An exposed ray inside the hypergraph cone}
\begin{recordtheorem}\label{Hypergraph-dimensions:statement1}
There is a family of primitive unit hypergraph cut tables $f$ on $k = 3(n^{2}+2n)$ terminals, $n \ge  2$, spanning exposed extreme rays even among normalized symmetric submodular functions. Every singleton is one. If a finite-dimensional quantum state has von Neumann entropy vector $t f$, $t > 0$ in natural units, every singleton is maximally mixed on its support of a common integer dimension $q$ and
\[
t=\log q\ge c n/\log^2(2n).
\]
Conversely every prime power $q$ with $\log (q) \ge  C n$ permits a pure stabilizer realization at scale $\log (q)$. Thus the smallest common local dimension on these rays is $\exp(k^{1/2+o(1)})$. The lower bound allows all quantum states.
\end{recordtheorem}

\label{argument:Hypergraph-dimensions:statement1}For a connected simple graph $G$, place a triple of terminals at each vertex. Take one unit hyperedge for each vertex consisting of that triple and a hidden point for each incident edge, with the ends of an edge sharing its hidden point. A hyperedge costs one if split. Let $S$ be vertices whose triples are entirely in a specified shore, $T$ those entirely outside and $R$ the split triples. Then the minimum after placing the hidden points is
\[
f_G=|R|+\nu(S,T),
\]
where $\nu$ is the maximum matching size across $S,T$. Indeed all split triples pay, and the remaining paying hyperedges must cover every crossing edge. Conversely each hidden point can satisfy all demands from uncovered ends since those demands agree. Use the bipartite matching theorem. For the main family take $G$ to be the incidence graph of $K_{n,n}$, inserting one vertex into each edge.

\section{Exposure}
Let $G$ be connected and triangle-free of minimum degree at least two. Write $h$ for either summand in any decomposition of $f$ into symmetric submodular functions vanishing at the empty set. Submodularity of the cut table follows by intersecting and uniting optimal shores. Every valid inequality tight in $f$ is tight in $h$. We use disjoint subadditivity and the triangle inequality for symmetric difference, the latter obtained from posimodularity and subadditivity. Posimodularity follows by complementing one argument of submodularity.

When every triple is split the sum of the contributions of each partial triple separately is tight by subadditivity. Complement symmetry, varying one choice at a time, shows complementary proper nonempty parts of a triple have equal $h$-values. Their differences sum to zero and each difference can be reversed independently. If there is no $S,T$ edge, the value of $h$ equals the sum of the contributions of the split parts. To see this, toggle one terminal in each whole triple. The triangle bound for the resulting all-split shore is tight for $f$. Cancel complementary partial contributions.

For adjacent $u,v$ put $u$ inside and $v$ outside and split all other triples. Adding the whole triple of $u$ to the inside parts of the others attains equality in subadditivity. Apply the same argument on the other side. Thus the values of $h$ on whole triples are equal along edges, a common number $b$ by connectivity.

Take two neighbours $u,w$ of $v$. Put $u$ inside and $w$ outside, splitting all remaining triples except that of $v$. However the terminals of $v$ are placed, $f$ is constant by the matching formula and nonadjacency of $u,w$. Hence $h$ is modular on that three-dimensional interval. At complementary nonempty proper parts of $v$ the values coincide by the no-edge case. An affine function on three bits with these equalities is constant, since each coefficient equals half their sum. At $v$ entirely outside the value is $b$ plus the other split contributions by tight subadditivity at $u$. Hence every partial triple costs $b$.

Now induct on the number of whole triples. In the presence of a crossing edge take a vertex $v$ of a minimum crossing cover. Deleting $v$ reduces the cover number by exactly one. Thus splitting $v$ leaves $f$ unchanged. With $v$ outside, adding either of two different terminals or both leaves the value unchanged. Tight submodularity determines $h$ at the original shore from these three smaller cases. Use complements if $v$ was inside. Thus $h = b f$. Polyhedrality gives exposure, and the tight slacks plus total entropy expose the same ray in the closed quantum cone, since zero total entropy forces symmetry by Araki–Lieb.

\section{Repeated labels and phases}
The total entropy is zero. Every nonempty part of one triple has entropy $t$. In a triple $A,B,C$ the conditional mutual information of $A$ and $C$ given $B$ is zero. Apply \href{https://arxiv.org/pdf/quant-ph/0304007}{Hayden, Jozsa, Petz and Winter, Theorem 6}. With $J$ the direct sum index at $B$, the outer systems are independent given $J$. Therefore
\[
t=I(A:C)\le\min\{I(A:J),I(C:J)\}\le H(J)\le S(B)=t.
\]
Equality at $B$ gives pure blocks. Equality on the outer systems gives pure conditional states with orthogonal supports since mixture entropy equals the mixing entropy. Equivalently the weighted Gram matrix has unchanged entropy under dephasing and is diagonal. Each triple is therefore a mixture of repeated orthogonal labels and the whole vector belongs to the product of those repetition spaces.

Splitting every triple reads the label distribution. Its entropy equals the sum of the singleton entropies, so the labels are independent. Write the amplitudes as the square root of the product law times a phase. For a general cut the labels of the split triples are visible on both sides. The entropy is $|R|t$ plus the average entanglement entropy of the conditional vector on $S,T$.

Leave just two vertices unsplit on opposite sides. For a nonedge, at every fixing of the other labels the conditional amplitude matrix is rank one because the average conditional entropy is zero. For an edge, the conditional entropy is at most $t$ by dephasing either side and must equal $t$ in every block. The two reduced matrices are diagonal with the original endpoint probabilities. Their ranks are equal, say $q$. Divide each row by the square root of its probability. The matrix is unitary, so normalization of each column gives $q$ times the column probability equal to one. Exchange the two ends. Connectivity gives a common uniform law throughout.

Fix reference symbols. For each subset $D$ of vertices take the alternating product of the phase evaluated with coordinates outside $E$ reset to reference for $E$ ranging over subsets of $D$. Exponents are $(-1)^{|D|-|E|}$. All factors multiply to the original phase by cancellation. If $D$ contains a nonedge, grouping the terms in fours gives factor one by the rank-one identities. Triangle-freeness leaves only singletons and edges. Remove singleton phases locally. Thus the vector is
\[
q^{-|V(G)|/2}\sum_x\prod_{uv\in E(G)} U_{uv}(x_u,x_v)\bigotimes_{v\in V(G)}|x_v,x_v,x_v\rangle .
\]
The edge factors have entries of modulus one and orthogonal rows. If $S,T$ admit a perfect matching, the conditional entropy attains the dimension bound on every block. Erasing within-side phases, the matrix of products over crossing edges therefore has orthogonal rows.

\section{From complex phases to permutations}
Let $G$ be the incidence graph of a connected simple graph $H$. At the incidence of $u$ with $e$ use the original vertex for the row index. Use symbols from $0$ through $q-1$. The row ratios below for nonzero $a$ form an orthonormal basis of the mean-zero functions of $b$ for uniform probability.
\[
D_{u,e}(a)(b)=U_{ue}(a,b)/U_{ue}(0,b).
\]
For $e$ joining $u$ and $v$ form
\[
B_e(a,a')=\frac1q\sum_b D_{u,e}(a)(b)D_{v,e}(a')(b).
\]
This is the overlap of one orthonormal basis with the conjugate of the other. Its determinant is nonzero and gives a bijection of $q-1$ letters supported on its nonzero entries. Use its inverse backwards.

If a letter returns around a simple cycle of $H$, put the original cycle vertices in $S$ and the inserted cycle vertices in $T$, splitting everything else. This incidence cycle has a perfect matching. The normalized inner product of the row of returning letters and the zero row is a product of the selected entries of $B$, by independent summation over the inserted labels. Every factor is nonzero. This contradicts orthogonality. Applying Corollary~2 of Part~II to $H=K_{n,n}$ proves the lower bound.

\section{A matching power in the exponent}
We give the integer version of the recursive construction of \href{https://cseweb.ucsd.edu/~dakane/zeroCycles.pdf}{Kane, Lovett and Rao}. Pad both classes to a power of two $m < 2n$. Reserve $m$ low binary digits indexed by the left vertices. Give edge $ij$ a one in digit $i$ precisely when $j$ is in the first half. Use $m$ further digits indexed by the right vertices with roles reversed. On higher digits repeat within the four quadrants using the same positions in all four. Stop at order one. There are fewer than $4m$ digits.

The alternating sum of the edge weights around any simple cycle is nonzero. Otherwise the first block must vanish because its signed digits are in $\{-1,0,1\}$ and its magnitude is less than $2^{m}$. Each digit vanishes by reducing successively modulo two. Thus all right vertices on the cycle lie in one half. The second block forces the same on the left. The cycle lies in one quadrant, contradicting recursion. The absolute sum is below $2m\,2^{4m}$.

Take any field of order $q$ with $q-1$ above this bound and generator $\gamma$ of its multiplicative group. Build the vertex by edge matrix of $H$, with entries $1$ and $-\gamma^{w_e}$ at the two ends of an edge of weight $w_e$. Every square submatrix admitting a perfect matching is nonsingular. Expand along rows or columns of degree one. In the remaining core all degrees are two since column degrees are at most two. A cycle block has no nonzero left null vector by propagation of the gain ratios and the nonzero alternating sum modulo $q-1$. Thus every submatrix has rank equal to the matching number of its support.

Use this weighted matrix and its transpose as the off-diagonal blocks of a symmetric matrix $K$ on the incidence graph, with zero diagonal blocks. For disjoint $S,T$ the two crossing blocks use disjoint rows and columns and have total rank $\nu (S,T)$. In the repeated-label vector use edge factors $\chi (K_{uv} x_{u} x_{v})$ for a nontrivial additive character. Conditional on the split labels, the rows up to phases are characters indexed by the corresponding crossing matrix. Distinct characters are orthogonal with equal multiplicities. The conditional entropy is $\nu (S,T) \log (q)$. Adding the split entropy gives the matching formula. Quadratic phases conjugate translations to Paulis, and repetition uses two zero ancillas and controlled additions. Thus the construction is a stabilizer state in every characteristic.

\section{A rank-\texorpdfstring{$2n$}{2n} transversal matroid}
The ground set consists of the vertices and edges of $H=K_{n,n}$. An element that is a vertex can be assigned only to itself and an edge to either end. Independence means distinct assignments exist. This is the bicircular matroid with one loop added at every vertex.

\begin{corollary}\label{Hypergraph-dimensions:transversal}
For this rank-$2n$ transversal matroid on $n^2+2n$ elements every variable has the same support size, at least $\exp(c n/\log^2(2n))$ in every positive multiple of its rank realized by finite classical entropies. Scalar linear representations require field size $2^{\Omega(n)}$. Every field of finite order at least $2^{Cn}$ suffices.
\end{corollary}
\begin{proof}\phantomsection\label{Hypergraph-dimensions:pf:transversal}
Suppose arbitrary finite random variables have all joint entropies equal to $t$ times its rank function, $t > 0$. The vertex variables are independent. Each edge variable is a function of its endpoints, independent of each, and either endpoint is determined by the other and the edge. These follow from the three-element ranks. Each edge function is a Latin square on the supports, since fixing either input gives a bijection onto the output support. All three variables are uniform, as varying the row sends a fixed column to every symbol and each row sends the same input law to the same output law. Connectivity gives a common $q = \exp (t)$.

Choose reference symbols at all vertices. Holding the edge output at its reference value defines a bijection of the nonreference symbols. If a symbol returns around a simple cycle, two input words give identical cycle outputs. Yet the cycle edges have rank equal to the number of cycle vertices and determine them. The same permutation bound therefore applies. For scalar linear representations choose the vertex columns as basis. All edge columns have nonzero entries at precisely their ends. Bijections with zero reference are then scalar multiplications. The abelian bound of Kane, Lovett and Rao, Theorem~1.4, gives $q-1\ge 2^{n/2-2}$. For sufficiency append the identity to the weighted incidence matrix and evaluate the forms on independent uniform elements. Matched minors expand at the identity columns.
\end{proof}

For related constructions of multilinear frame matroids from matrix gains see \href{https://hexagonmath.org/pdf/2612.10779v1}{Farràs, Theorem 3.6, Hexagon 2612.10779v1}. The arbitrary-state and arbitrary-law lower bounds here use no linearity hypothesis on a realization.

\begin{research}\label{question-2}
Let $Q(k)$ be the least threshold such that every prime power $q\ge Q(k)$ realizes all integral $k$-terminal hypergraph cut tables in the minimum local dimensions by stabilizer states. Is $\log Q(k)=o(k)$, or can a linear lower bound be forced by a family of cut tables?
\end{research}

\endgroup
\par\medskip

\clearpage
\begingroup
\def\theHsection{IV.\arabic{section}}
\def\theHmaintheorem{IV.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{IV.\arabic{figure}}
\def\theHtable{IV.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{IV.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{IV. Simultaneous entanglement of assistance for stabilizer states}{chapterIV}
\phantomsection\label{part-Simultaneous-assistance}
\markboth{Eren Ercan}{Part IV}
\begin{center}
{\scshape Part IV}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Simultaneous entanglement of assistance for stabilizer states\end{minipage}
\end{center}

\section{One basis per site}
Let $V$ index the sites of a pure stabilizer state linear over the field of order $q$, a prime power. A site can hold several $q$-level systems. A request is an unordered pair of nonempty disjoint sets $A,B$. The other sites measure their own systems. With entropy $s$ in base $q$ define
\[
\lambda(A:B)=\min_{A\subseteq X\subseteq V\setminus B}s(X).
\]
\begin{recordtheorem}\label{Simultaneous-assistance:statement1}
For at most $q$ requests there is a single stabilizer basis per site. For each request, measuring just its helpers in these bases gives equiprobable outcomes. Every outcome leaves a pure state with flat Schmidt spectrum of rank $q^{\lambda(A:B)}$. The choices are independent of outcomes. For fixed helpers the conditional states agree up to products of local Pauli operators.
\end{recordtheorem}

The requests are alternatives. A common set of helpers can be measured before the request is known. In particular all requested bipartitions of the same retained set are realized by one state. The rank is optimal since a local projection cannot increase Schmidt rank across any separating cut and the original spectra are flat.

\begin{recordtheorem}\label{Simultaneous-assistance:statement2}
The number $q$ is sharp. For every $q$ one state with a common helper holding one $q$-level system has $q+1$ bipartitions of the remaining sites such that no nonzero rank-one projection of the helper attains the entropy bound for all of them.
\end{recordtheorem}

The regularized capacity for one pair is discussed in \href{https://arxiv.org/pdf/quant-ph/0608223}{Leung, Oppenheim and Winter, Section VIII.B}. The graph-theoretic antecedent for a single binary site is Oum’s vertex-minor linking theorem, reviewed in \href{https://arxiv.org/pdf/2106.03414}{Lee and Oum}. The issue here is simultaneous preservation when a cut must keep every site intact, including a site with many elementary systems.

\section{The excluded subspaces}
For $d_{v}$ systems at a site $v$ let $W_{v}$ be the standard alternating space of dimension $2d_{v}$ over the field. For $X$ a set of sites write $W_X$ for the direct sum and $d_X$ for the sum of system counts. The stabilizer has Lagrangian label space $L$, a totally isotropic subspace of dimension equal to the total system count. One Pauli label $(a,b)$ acts by translation by $a$ and multiplication by a character $\chi (b\cdot x)$ up to a scalar. Use a nontrivial additive character. Commuting with an entire field line is equivalent to field symplectic orthogonality by nondegeneracy of the trace pairing.

The only label of nonzero trace is zero. Choose phases on an additive basis of the commuting labels so the generators have prime order, and extend by products. Averaging the group gives a projector. After tracing out the complement of $X$ only labels supported on $X$ survive. Hence the reduced state is flat and
\[
s(X)=d_X-\dim(L\cap W_X).
\]
The function is symmetric by purity and submodular by the dimension formula. Different phase characters on a given $L$ differ by Pauli conjugation since the symplectic trace pairing is nondegenerate.

At helper $v$ measure the commuting Paulis of a line $\ell$ with generator $z$ in $W_{v}$. If $z$ does not belong to $L$, the $q$ outcomes are equiprobable by the trace rule. The surviving labels on the remaining systems are
\[
L'=\big((L\cap\ell^\perp)+\ell\big)/\ell\quad\text{in }\ell^\perp/\ell .
\]
Indeed the old stabilizers commuting with the measured line survive, together with that line. This space is maximal since $L$ is its own symplectic orthogonal. Completing $z$ to a symplectic basis at $v$ identifies the quotient with one fewer local system. The remaining symplectic pairs act as Paulis in each eigenspace, by translating a joint eigenvector through all other eigenvalues.

For any shore $X$ excluding the helper define the projection
\[
P_X=\pi_v(L\cap W_{X\cup\{v\}}),\qquad \dim P_X=d_v+s(X)-s(X\cup\{v\}).
\]
These spaces increase with $X$ and contain all purely local stabilizer labels at $v$. If $z$ is not a local stabilizer, then
\[
s'(X)=s(X)-{\bf1}_{\{z\in P_X\}}.
\]
Indeed old labels which become supported on $X$ have restriction at $v$ in $\ell$ and support contained in $X$ together with $v$. They automatically commute with $\ell$ and project injectively modulo $\ell$. Thus at most one unit is lost and cuts with positive integral slack are harmless.

\begin{recordlemma}\label{Simultaneous-assistance:statement3}
Each request excludes at most two subspaces in dimension $2d_{v}$, each of dimension at most $d_{v}$. When both occur they are symplectically orthogonal to one another.
\end{recordlemma}

\label{argument:Simultaneous-assistance:statement3}Orient each minimum cut so its displayed shore excludes $v$. The shore may contain $A$ or $B$. In each nonempty family the union $X$ is minimizing by submodularity. Its $P_X$ covers the forbidden subspaces for that family. The dimension bound follows because adding the helper cannot improve a minimum.

If both unions $X,Y$ occur, their differences $X_{0} = X\setminus Y$ and $Y_{0} = Y\setminus X$ are minimizing by posimodularity, which follows from submodularity and symmetry. Submodularity on $X$ and $X_{0}$ together with $v$ gives the first inequality below, while posimodularity on $X$ together with $v$ and $Y$ gives the second.
\[
s(X\cup\{v\})\le s(X_0\cup\{v\}),\qquad s(X\cup\{v\})\ge s(X_0\cup\{v\}).
\]
The projection formula and inclusion imply $P_X=P_{X_0}$. Likewise $P_Y=P_{Y_0}$. Stabilizers supported on the two reduced shores together with $v$ meet only at $v$. Their projections are orthogonal by isotropy. This proves the lemma.

Both orientations matter. With independent Bell pairs joining $A$ to the first system of $v$ and $B$ to the second, the two spaces are complementary symplectic planes. Counting only one orientation would miss forbidden measurements.

\section{Proof of Theorem 1}\label{argument:Simultaneous-assistance:statement1}
Process sites in a fixed order. Maintain a label space for each request, reducing it at a site only if that site helps the request. The current local symplectic space at the site is identical for all requests in which it helps. At $d = 1$ two orthogonal lines in a symplectic plane coincide. At most $q$ out of $q+1$ lines are forbidden. At $d \ge  2$ the number of excluded nonzero vectors is at most
\[
2q(q^d-1)<q^{2d}-1.
\]
Choose a line outside the union. It avoids every local stabilizer in the relevant requests and preserves each minimum. Continue until the site has no systems left. Successive quotient lines lift to one maximal commuting space in the original site, giving a single basis. Unused sites take arbitrary bases. Every measurement outcome is equiprobable and the label space after each step is independent of it. Finally there is only one cut between the two surviving blocks. The entropy formula and the Pauli character argument give all claims.

\section{Proof of Theorem 2}\label{argument:Simultaneous-assistance:statement2}
Take one nonzero vector $z_{i}$ on each of the $q+1$ lines at a single helper $v$. Introduce a private system $u_{i}$ per line and one system $w_{ij}$ per unordered pair. Put $A_{i}$ equal to $u_{i}$ together with all systems for pairs involving $i$. A generator $g_{i}$ has component $z_{i}$ at $v$ and a nonzero label at $u_{i}$. At $w_{ij}$ set the two components of $g_{i}$ and $g_{j}$ to have alternating pairing equal to the negative pairing of $z_{i},z_{j}$. All other components are zero. The private components guarantee independence and the pairings make the span isotropic.

Take the normalized stabilizer projector for this span and purify it by adding systems outside all $A_{i}$. A symplectic basis of the orthogonal quotient can be paired with its copy of opposite symplectic form, giving a Lagrangian space whose restriction supported on the old sites is just the original span. Only multiples of $g_{i}$ are supported on $A_{i}$ together with $v$, by the private coordinates. None except zero are supported in $A_{i}$ alone or at $v$ alone. Hence $s(A_{i})$ and $s(A_{i}$ together with $v$) both equal the number of sites in $A_{i}$. Take the opposing block to consist of every remaining system except the helper.

After projection onto a unit vector $\xi$ at $v$, the different multiples of $g_i$ give orthogonal Pauli matrices on $A_i$. Maximal mixing therefore requires
\[
     \langle\xi,P_z\xi\rangle=0,\qquad 0\ne z\in\mathbb F_q z_i,
\]
where $P_z$ is a Pauli with label $z$. The $q+1$ lines partition the nonzero labels. These equations would give $|\xi\rangle\langle\xi|=I/q$, which is impossible.

\subsection*{Mean entropy loss at the first impossible request count}
\begin{proposition}\label{assistance-mean}
In the preceding example let $\rho_i$ denote the state on $A_i$ after a rank-one outcome and $d_i=q^{|A_i|}$. For entropy in base $q$ put
$\overline L=(q+1)^{-1}\sum_i(\log_q d_i-S_q(\rho_i))$.
For every outcome,
\[
 \overline L\ \ge\ \frac{q\log q-q+1}{(q^2-1)\log q}.
\]
A Pauli basis gives $\overline L=1/(q+1)$ at every outcome. The minimum average loss, even allowing arbitrary rank-one measurements, is therefore asymptotic to $1/q$.
\end{proposition}
\begin{proof}
Use natural logarithms in the calculation. In $D_i=d_i\rho_i$ the identity has coefficient one and the other $q-1$ Pauli coefficients have moduli $|\langle\xi,P_z\xi\rangle|$ on the line above. In particular $0\le D_i\le qI$. Orthogonality first on the retained systems and then on the helper gives
\[
 \sum_i\frac{\operatorname{Tr}\big((D_i-I)^2\big)}{d_i}
 =\sum_{z\ne0}|\langle\xi,P_z\xi\rangle|^2=q-1 .
\]
For $0\le u\le q$,
\[
 u\log u-u+1\ \ge\ \frac{q\log q-q+1}{(q-1)^2}(u-1)^2 .
\]
Indeed the quotient on the left after division by $(u-1)^2$ is
$\int_0^1(1-t)/(1+t(u-1))\,dt$, decreasing in $u$, with the endpoint values by continuity. Apply the inequality to $D_i$, take normalized traces, and divide the sum by $(q+1)\log q$.

For an eigenvector of one Pauli line, all its $q-1$ nontrivial expectations have modulus one. The remaining lines have zero expectations. The exceptional $D_i$ has normalized second moment $q$ and normalized first moment one. Since $D_i\le qI$, its only eigenvalues are $0,q$. The entropy deficit is exactly one on this request and zero on the others.
\end{proof}

\section{Networks and common scales}
\begin{recordcorollary}\label{Simultaneous-assistance:statement4}
Let $f$ be the terminal minimum cut table of an integral hypergraph on $k$ terminals. Give each unit of each hyperedge a $q$-level GHZ state shared by its incident vertices. One deterministic protocol using local operations and classical communication yields a single terminal state with $f(i)$ elementary systems at terminal $i$. For $m \le  q$ specified pairs $A:B$, measuring the free terminals in fixed local bases gives flat rank $q^{f(A:B)}$ for every outcome. Here $f(A:B)$ minimizes over all free terminal placements. In particular the following field sizes suffice.
\[
q\ge 2^{k-1}-1\quad\text{for all bipartitions},\qquad q\ge(3^k-2^{k+1}+1)/2\quad\text{for all partial requests}.
\]
\end{recordcorollary}
\begin{proof}\label{argument:Simultaneous-assistance:statement4}A unit GHZ state contributes one exactly on cuts splitting its hyperedge. Prepare $f(i)$ local Bell pairs at terminal $i$, retaining one end of each as an output block. By the \hyperref[Hypergraph-States:paths]{port lemma in Part~I} the resulting cut minimum is $f(A:B)$. Apply Theorem~1 with the old sites first. Local Pauli corrections fix one output state and merely permute later stabilizer outcomes. The request counts give the thresholds.
\end{proof}

\begin{recordcorollary}\label{Simultaneous-assistance:statement5}
For any pure prime-$p$ stabilizer table $s$, let $g$ be its minimum over all placements of helper sites for each retained bipartition. For every integer $l \ge  1$ with $p^{l} \ge  2^{k-1}-1$ the table $l g$ is the base-$p$ entropy table of a pure stabilizer state. Indeed, extend the Lagrangian space to the field of order $p^{l}$. All dimensions in the entropy formula are unchanged by scalar extension. Apply Theorem~1 and return to prime units. Tensor products realize sums, so clearing denominators and taking limits shows that the closed pure stabilizer cone for a fixed prime is preserved by this minimization.\label{argument:Simultaneous-assistance:statement5}
\end{recordcorollary}

\begin{recordcorollary}\label{Simultaneous-assistance:statement6}
For any prime power $q$ and any field-linear stabilizer resource, the extension of degree $l$ works on $l$ physical copies of that very resource. Hence up to $q^{l}$ alternative requests can be handled simultaneously on those copies. In particular $\lceil\log_q(2^{k-1}-1)\rceil$ copies, with at least one copy, suffice to attain the full table of terminal bipartitions, in base-$q$ units multiplied by the copy number.
\end{recordcorollary}

\begin{proof}[Proof of Corollary~6]\label{argument:Simultaneous-assistance:statement6}Choose the large-field additive character by composing the original character with $x \mapsto  \operatorname{Tr}(\kappa x)$ for some nonzero $\kappa$. It suffices to choose an orthonormal basis of the large field over the small one for the symmetric form $\operatorname{Tr}(\kappa xy)$. In this basis the Pauli characters and the trace symplectic pairing split across copies, and the extended label equations hold separately per coordinate. The resulting stabilizer state is the tensor power up to local Pauli corrections. Measurements in the large field are joint stabilizer measurements of the copies within each site.

In odd characteristic multiplying by $\kappa$ multiplies the determinant of the trace form by the norm of $\kappa$, as follows from the determinant of multiplication. This norm takes all nonzero values by cyclicity. Choose square discriminant. Diagonalize and rescale to diagonal entries one and a fixed nonsquare. The number of nonsquares is even. A pair can be changed to two ones since every field element is a sum of two squares by intersecting two translated square sets of size $(q+1)/2$. For a sum $x^{2}+y^{2}$ equal to the nonsquare, the columns $(x,y)$ and $(-y,x)$ give the required change in the reverse direction.

In characteristic two use $\kappa =1$. The trace pairing is nondegenerate and nonalternating because squaring is surjective and trace is nonzero. Split off unit vectors, rescaling by square roots, and absorb any remaining hyperbolic planes using a unit vector $e$ and a hyperbolic pair $a,b$. The vectors $e+a$, $e+b$, $e+a+b$ form an orthonormal triple.

\end{proof}

For $q = 2$ this gives at most $k-1$ copies for $k \ge  2$. Part~V, Theorem~1, gives a matching linear lower bound even for a single helper. Choose its rank parameter proportional to $k$ and pad the retained list with pure sites as necessary.

\clearpage
\endgroup
\begingroup
\def\theHsection{V.\arabic{section}}
\def\theHmaintheorem{V.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{V.\arabic{figure}}
\def\theHtable{V.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{V.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{V. Exact scales on exposed quantum entropy rays}{chapterV}
\phantomsection\label{part-Attainable-scales}
\markboth{Eren Ercan}{Part V}
\begin{center}
{\scshape Part V}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries Exact scales on exposed quantum entropy rays\end{minipage}
\end{center}

\section{A linear lower bound with one helper}
\begin{recordtheorem}\label{Attainable-scales:statement1}
Fix a prime $p$. For every $r \ge  4$ there is a pure stabilizer state on one helper and $k = O_{p}(r)$ other sites, each retained site holding one $p$-level system. Minimize its base-$p$ entropy table over the two possible placements of the helper, and call the result $f$. Every singleton of $f$ equals one. The ray of $f$ is exposed even in the cone of symmetric submodular functions vanishing at the empty set. Its finite-dimensional quantum realizations have precisely the following positive scales.
\[
\{t>0:\ S_p(\rho)=tf\}=\{r,r+1,r+2,\ldots\}.
\]
Every permitted scale $l$ is attained by measuring the helper on $l$ copies in a single basis. Every outcome gives the same state up to local corrections. The necessity allows arbitrary finite dimensions and arbitrary quantum states. For fixed $p$ this gives local dimension at least exponential in $k$ on every retained site. For each fixed $p$ the universal upper bound of $\lceil\log_p(2^{k-1}-1)\rceil$ copies in Part~IV, Corollary~6, has the right linear order.
\end{recordtheorem}

\begin{recordtheorem}\label{Attainable-scales:statement2}
There is a free extension of a rank-$r$ binary matroid on $O(r)$ elements whose classical entropy realizations in bits also have precisely the integer scales $l \ge  r$. The same holds over every fixed prime with base-$p$ entropies.
\end{recordtheorem}

\section{A list of forms that forces its own addition law}\label{argument:Attainable-scales:statement1}\label{argument:Attainable-scales:statement2}
Choose a list $V$ of nonzero linear forms in $r$ variables over the prime field. For every independent pair $a,b$ of input vectors require a listed form $v$ with $v(a) = 0$ and $v(b) \ne  0$. A uniform random form works for a given pair with probability $(p-1)/p^{2}$. A union bound over fewer than $p^{2r}$ pairs gives such a list of $O_{p}(r)$ forms. Delete zeros. Consequently the listed forms in each hyperplane span that hyperplane. Also $V$ cannot lie in the union of two proper hyperplanes. For independent normals $a,b$ take a form vanishing at $a-b$ but nonzero at $a$. It is nonzero at both. In particular every partition of $V$ has a spanning side. Deleting any one form leaves a spanning list, since a singleton lies in a proper hyperplane.

Add the $r$ coordinates, their sum $P$ and the forms $x_{1}+x_{i}$ for all $i > 1$. For each $i > 1$ fix $j$ outside $\{1,i\}$. Add the following two forms for every $c$ in the prime field.
\[
U_c=c x_1+x_i,\qquad V_c=c x_1+x_i+x_j.
\]
The size remains $O_{p}(r)$. Duplicates may be dropped. We claim that if random variables corresponding to these forms have joint entropies $t$ times their linear ranks, $t > 0$, they must be the forms on independent uniform vectors in a single vector space $E$ over the prime field, up to separate bijections of their alphabets. In particular $t$ is the integer dimension of $E$.

A linear dependence expressing one form in terms of others gives conditional entropy zero, hence functional dependence. Independent forms give independent variables. The coordinate variables are independent, and $P$ is a function of them bijective in each input when the others are fixed. Recoverability gives injectivity. Independence of $P$ from the other $r-1$ inputs gives surjectivity on supports. These facts imply uniformity. For every fixing of the other inputs the law of one input is permuted to the same output law. Vary one of the other inputs and a fixed symbol visits every output. Thus all output probabilities coincide. Choose reference inputs and call the reference output $0$. Identify each coordinate alphabet with that of $P$ via its restriction to the corresponding axis.

Write $s \star _{i} u$ for the value of $P$ with only inputs $1$ and $i$ changed to $s$ and $u$. The variable for $x_{1}+x_{i}$ determines $P$ on this slice and has the same entropy. Indeed $P$ on the slice is uniform by bijectivity, and the pair is independent of the other inputs. Thus the two variables on the slice are equivalent. The same sum together with the remaining coordinates determines $P$ on all inputs. Replacing $(s,u)$ by $(s \star _{i} u,0)$ therefore preserves $P$. Eliminating two positions in either order yields
\[
(s\star_i u)\star_j v=(s\star_j v)\star_i u\quad (i,j>1,\ i\ne j).
\]
At $s = 0$ each operation is the opposite of any other one. There are at least three, so all are identical and commutative. The identity then gives associativity. Bijectivity gives inverses. $P$ is the sum in this abelian group. Every subset sum on the list can be labelled by its group sum, since restricting the complementary inputs to zero identifies it with that slice of $P$, again by equal entropy.

Label the variables for $U$ and $V$ above to be the identity on the $i$th axis. This is possible by recovery and independence just as for $P$. For the inputs $(s,u,v)$ at positions $(1,i,j)$, one has $V_c(0,u,v) = u+v$ since $V_c$ is determined by $x_{1}$ and $x_{i}+x_{j}$, the latter present at $c = 0$. Using the determining pairs $(U_c,x_{j})$ and $(x_{1},x_{i}+x_{j})$, and evaluating at $s = 0$ and $v = 0$ respectively, gives
\[
V_c(s,u,v)=U_c(s,u)+v=U_c(s,u+v).
\]
Thus $U_c(s,u) = F_c(s)+u$. The form $V$ with coefficient $c+1$ is determined by $U_c$ and $x_{1}+x_{j}$. At $s = 0$ the determining function is addition, so $F$ with coefficient $c+1$ equals $F_c(s)+s$. As $F_{0} = 0$, cycling through the prime field kills every element by $p$. The group is $E = \mathbb F_{p}^{l}$, and $F_c(s) = cs$.

For any remaining form, one can redistribute two nonzero input terms while holding their weighted sum fixed. For a pair involving position one this follows directly from the $U$ variables. If the coefficient at position one is nonzero, all moves can use that pivot. Otherwise, for nonzero coefficients $a_{i},a_{j}$, use the forms $(a_{i}/a_{j})x_{i}+x_{1}$ and $x_{j}-x_{1}$, available up to scalar. A change of $x_{1}$ preserves both when the weighted pair sum is fixed. The target is independent as a function of $x_{1}$ and is determined by the two displayed forms and the coordinates outside $\{1,i,j\}$. Hence the move preserves its output. These moves connect each fibre by eliminating one coordinate at a time into a fixed pivot. The output is a function of the group-valued form and is bijective with it by equal entropy. This proves the claim.

\section{The state and its cut table}
Freely adjoin an element $Y$ to the matroid of $V$. This adds one to the rank of a set until rank $r$ is reached. Give every old element three parallel copies and leave $Y$ single. Denote the rank by $R$ and the new ground set by $T$. Define
\[
f(A)=\min\{R(A),R(T\setminus A)\}.
\]
The original stabilizer vector is the uniform superposition over $x \in  \mathbb F_{p}^{r}$ and $z \in  \mathbb F_{p}$ with $(x,z)$ at the helper, three separate sites carrying the same $v(x)$ for each listed form, and $z$ at $Y$. This is uniform on a linear subspace. Tracing the helper makes the labels classical, so the entropy on a retained set is its old rank plus one if it contains $Y$. Placing the helper on the other side gives the complementary expression. Their minimum is $f$, because the side without $Y$ has rank at most $r$. Every singleton costs one.

\section{Why an arbitrary quantum realization has a large scale}
Suppose a state realizes $t f$ in base $p$ for positive $t$. Its full entropy is zero, hence it is pure. In each triple all seven nonempty subsystem entropies are $t$. For a triple $A,B,C$ the conditional mutual information of $A$ and $C$ given $B$ vanishes. Use \href{https://arxiv.org/pdf/quant-ph/0304007}{Hayden, Jozsa, Petz and Winter, Theorem 6}. In the direct sum decomposition at $B$, conditionally on the classical block index $J$ the outer systems are independent. Data processing gives
\[
t=I(A:C)\le\min\{I(A:J),I(C:J)\}\le H(J)\le S(B)=t.
\]
Equality makes the conditional states at $B$ pure and the outer states pure and distinguishable. For the latter, their mixtures have entropy $H(J)$ and the conditional entropy is zero. The Gram matrix of the weighted pure vectors has diagonal law $J$, so equality of its entropy with that of the diagonal forces it to be diagonal. Thus each triple has a mixture of repeated orthogonal labels. The global vector lies in the product of the corresponding repetition spaces.

Reading one site from each of any selection of triples gives a classical distribution with entropy $t$ times the old rank. The opposite side contains a spanning list. By the preceding claim $t = l$ is integral. Absorbing phases in unit vectors at $Y$, the state has the form
\[
|E|^{-r/2}\sum_{x\in E^r}\bigotimes_{v\in V}|v(x)\rangle^{\otimes3}\,|\xi_x\rangle_Y,\qquad E=\mathbb F_p^l.
\]
For each nonzero $a$ in $\mathbb F_{p}^{r}$ read one site from every form vanishing at $a$. They span a hyperplane. Their labels determine the coset of the subgroup $\{au:u\in E\}$ containing $x$. The read systems have entropy $(r-1)l$ and together with $Y$ have entropy $rl$. Thus they are independent of $Y$. Each coset gives the same uniform mixture of $p^{l}$ pure vectors at $Y$, with entropy $l$. Equality forces those vectors to be orthonormal. Every coset spans the same support of dimension $p^{l}$.

Fix one nonzero $u \in  E$. For any distinct $a,b$ in $\mathbb F_{p}^{r}$ the inputs $au$ and $bu$ belong to a common coset for direction $a-b$. The corresponding vectors are therefore orthogonal.
\[
\{\xi_{au}:a\in\mathbb F_p^r\}\text{ is orthonormal in a space of dimension }p^l,\qquad l\ge r.
\]
\section{Sufficiency and the classical analogue}
For $l \ge  r$ identify $E$ with $\mathbb F$ of order $p^{l}$ and choose $\theta _{1},\ldots ,\theta _{r}$ linearly independent over the prime field. Use $Y = \theta \cdot x$ in the uniform superposition with repeated old labels. The new coefficient vector avoids every proper subspace defined over the prime field, so these forms represent $R$ over $E$. In any partition the old labels of at least one side span $x$. Tracing that side gives a classical uniform marginal on the image of the other side. This proves the formula $l f$ on all subsets.

On $l$ copies of the original resource the helper measures the basis below, with $b \in  E^{r}$, $c \in  E$ and a fixed nontrivial additive character $\chi$ of $E$.
\[
|E|^{-r/2}\sum_{x\in E^r}\chi(b\cdot x)|x,\theta\cdot x+c\rangle.
\]
Different offsets have disjoint support. Characters give orthogonality for fixed offset. The offset can be corrected at $Y$ and the phases at the coordinate sites. This proves sufficiency for every branch.

For the classical free extension use the same forms without repetition. In any entropy realization the old variables obey the addition-law claim. The new variable is a function of $x$ and is independent of every hyperplane readout. On each coset it must take $p^{l}$ distinct values with the same uniform law. The special inputs $au$ then require $p^{r}$ different values. This proves Theorem~2.

\section{Exposure of the ray}
Let $h$ be either summand of $f$ in the cone of symmetric submodular functions vanishing at the empty set. Every tight submodularity, subadditivity or posimodularity inequality remains tight. Posimodularity follows by complementing one argument of submodularity.
\[
h(U)+h(W)\ge h(U\setminus W)+h(W\setminus U).
\]
On sets containing at most one member of each triple and optionally $Y$, the function $f$ equals rank. Fix a site $i$. Choose an old basis avoiding its underlying form, possible by redundancy, and take its three disjoint copies $B_{1},B_{2},B_{3}$. Write $h(i\mid U)$ for the increment of adding $i$. Posimodularity on $B_{j}+i$ and $B_{m}+i$ for $j \ne  m$ gives $h(i\mid B_{j})+h(i\mid B_{m})=0$, since both corresponding increments for $f$ vanish. All three therefore vanish. Any chosen representatives of the basis can be used in the first copy.

On a fixed selection of one representative per triple and $Y$, let $U$ span $i$ and avoid it. Enlarge $U$ by the above basis using the representatives on this selection. The three increments of $f$ at $U$, the basis and their union vanish. Tight diminishing returns yields $h(i\mid U) = 0$. Independent sets have additive $h$. Removing each element of a circuit in turn shows its singleton weights coincide. The coordinates and their sum form one circuit. Every remaining element, including $Y$, is joined to the basis by its fundamental circuit. Thus $h$ is a multiple of rank on each selection and the common site $Y$ fixes the same multiplier for all selections.

Within a triple $i,j,m$, diminishing returns gives $h(i\mid j) = h(i\mid jm) = h(i\mid m)$. Posimodularity gives $h(i\mid j)+h(i\mid m)=0$. Hence pairs cost the same as singles. Orient any cut so $R(A) \le  R(T\setminus A)$. If $i,j$ are inside and $m$ outside, tight posimodularity on $A$ and $\{i,m\}$ gives $h(A)=h(A\setminus\{i\})$. If all three lie inside, tight submodularity on $A\setminus \{i\}$ and $A\setminus \{j\}$ determines $h(A)$ from three smaller sets. These deletions preserve the orientation by rank. Induction proves proportionality everywhere.

This polyhedral cone has exposed extreme rays. Summing its tight submodular slacks together with total entropy exposes the same ray in the closed quantum entropy cone. Zero total entropy enforces symmetry by Araki–Lieb. This proves Theorem~1.

\section{Scope}
The result concerns minimization of pure stabilizer entropy tables. The triple constraints used here violate monogamy of mutual information, since the three pair entropies sum to $3t$ and the singleton and triple entropies sum to $4t$. Consequently this construction does not assert an exponential dimension lower bound for ordinary graph-cut tables. An additional restriction would be needed to put such a ray in the graph-cut cone.

\begin{corollary}\label{Attainable-scales:closure}
Let $E$ consist of the entropy vectors of finite-dimensional pure states in base $p$ and $R=\mathbb R_{\ge0}f$. Then
\[
 \overline E\cap R=R,\qquad
 \overline{E\cap R}=E\cap R=\{0\}\cup\{lf:l\in\mathbb Z,\ l\ge r\}.
\]
Consecutive positive realized tables have maximum-norm distance $r$.
\end{corollary}
\begin{proof}\phantomsection\label{Attainable-scales:pf:closure}
For each $t>0$ take integer $l>\max(t,r)$ and a pure vector at scale $l$. Superpose it with a product vector in new orthogonal local summands, with squared weights $t/l$ and $1-t/l$. Tracing out any nonempty complement kills coherence, so the nontrivial marginal entropies are $tf$ plus the base-$p$ binary entropy of $t/l$. The full entropy is zero. Let $l$ tend to infinity. The maximum of $f$ is $r$, proving the spacing.
\end{proof}

\begin{research}\label{question-3}
Which additive subsemigroups of the positive integers occur as the exact quantum scales of a primitive integer vector spanning an exposed ray of the closed quantum entropy cone, in a fixed prime base? In particular, can every numerical semigroup be prescribed?
\end{research}

\clearpage
\endgroup
\begingroup
\def\theHsection{VI.\arabic{section}}
\def\theHmaintheorem{VI.\arabic{maintheorem}}
\def\theHtheorem{\theHsection.\arabic{theorem}}
\def\theHfigure{VI.\arabic{figure}}
\def\theHtable{VI.\arabic{table}}
\def\theHequation{\theHsection.\arabic{equation}}
\def\theHrecord{VI.\arabic{record}}
\setcounter{section}{0}\setcounter{maintheorem}{0}\setcounter{theorem}{0}
\setcounter{equation}{0}\setcounter{figure}{0}\setcounter{table}{0}\setcounter{record}{0}
\pdfbookmark[0]{VI. The cost of stabilizer measurements in simultaneous entanglement of assistance}{chapterVI}
\phantomsection\label{part-Stabilizer-loss}
\markboth{Eren Ercan}{Part VI}
\begin{center}
{\scshape Part VI}\par\medskip
\begin{minipage}{.94\linewidth}\centering\large\bfseries The cost of stabilizer measurements in simultaneous entanglement of assistance\end{minipage}
\end{center}

\newcommand{\F}{\mathbb F}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}

\section{Introduction}\label{Stabilizer-loss:sec:intro}

Let a pure stabilizer state be shared by a helper $v$ and a set of remaining parties. A request is a bipartition $A:B$ of the remaining parties. The helper must choose one orthonormal measurement basis before learning which partition matters. Each nonzero outcome leaves a pure state on the remaining parties. Its entanglement across $A:B$ is at most
\[
                         \lambda_A=\min\{S(A),S(B)\},
\]
where $S$ refers to the input and uses logarithms in base $p$. Indeed stabilizer spectra are flat, and projection at the helper cannot increase Schmidt rank across either original cut. We ask how much is lost when the basis must be a joint eigenbasis of commuting Paulis.

For a measurement define its loss as the maximum of $\lambda_A-S_{\rm out}(A)$ over the requests and nonzero outcomes. Let $D_p(m)$ be the supremum of the minimum loss over stabilizer bases, among pure stabilizer inputs with at most $m$ requests for which \emph{some} orthonormal basis has loss zero. The helper may hold any finite number of $p$-level systems.

\begin{maintheorem}\label{Stabilizer-loss:th:main}
For each fixed prime $p$,
\[
                     D_p(m)=\Theta_p(\sqrt{\log_p m})
                     \qquad(m\longrightarrow\infty).
\]
With at most $N$ elementary systems in all and any number of requests, the corresponding supremum has order $\sqrt N$. The upper bound applies even without the zero-loss hypothesis. In the lower bound every individual stabilizer measurement vector loses at least $h$ units on some request, where $h\ge c_p\sqrt{\log_p m}$. The helper contains $O_p(h)$ elementary systems. Every unit vector attaining all the bounds has squared overlap at most $p^{-h}$ with every stabilizer state.
\end{maintheorem}

\begin{maintheorem}\label{Stabilizer-loss:th:hard}
For every fixed prime $p$ it is NP-hard, given a stabilizer input and a rational distribution on a list of requests, to distinguish the following cases.
\begin{enumerate}
\item A stabilizer basis attains all bounds for every outcome.
\item Every unit measurement vector has mean loss at least $\eta_p>0$ over requests.
\end{enumerate}
The helper is maximally mixed and the resource depends only on its size. Deciding the existence of a lossless stabilizer basis is NP-complete.
\end{maintheorem}

\begin{maintheorem}\label{Stabilizer-loss:th:eight}
There is a pure qubit stabilizer input with a six-qubit helper and eight requests. One orthonormal basis attains all eight bounds on every outcome. Every stabilizer vector loses at least one bit on at least one request.
\end{maintheorem}

The requirement is simultaneous across cuts on a common postmeasurement state. For multipartite entanglement of assistance in the regularized setting see Leung, Oppenheim and Winter \cite[Section VIII.B]{LOW}. Our lower bound allows arbitrary joint stabilizer bases on the helper. In particular it includes choices that couple all its elementary systems. We will realize whole subspaces of Pauli labels as tests on the helper. The obstruction to an optimal stabilizer measurement then becomes a statement about linear subspaces in the support of a Pauli characteristic function.

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.30\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Worst simultaneous loss & Theorem~\ref{Stabilizer-loss:th:main}, Sections~\ref{Stabilizer-loss:sec:upper} and~\ref{Stabilizer-loss:sec:collective}. The upper bound is a symplectic counting estimate.\\
Computational hardness & Theorem~\ref{Stabilizer-loss:th:hard}, Section~\ref{Stabilizer-loss:sec:complexity}. A graph colouring gap controls every complex measurement vector.\\
Six helper qubits & Theorem~\ref{Stabilizer-loss:th:eight}, Section~\ref{Stabilizer-loss:sec:small}. Seven parity tests and one complementary subspace suffice.\\
Prescribed Pauli zeros & Proposition~\ref{Stabilizer-loss:prop:realize}. Every finite list of subspaces of at most half dimension is realized by one stabilizer input.\\
All primes & Lemma~\ref{Stabilizer-loss:lem:monomial} and Proposition~\ref{Stabilizer-loss:prop:avoid}. A polynomial identity bounds the size of each linear section.\\
\bottomrule
\end{tabularx}
\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},>=Latex]
\foreach \a/\x/\y in {000/0/0,100/2.5/0,010/0/2.25,110/2.5/2.25,001/1/1,101/3.5/1,011/1/3.25,111/3.5/3.25}
\coordinate (p\a) at (\x,\y);
\draw[MidnightBlue,line width=.7pt] (p000)--(p100)--(p110)--(p010)--cycle (p010)--(p011)--(p111)--(p110) (p100)--(p101)--(p111);
\draw[densely dashed,gray] (p000)--(p001)--(p011) (p001)--(p101);
\foreach \a/\pos in {000/below,100/below,010/left,110/below left,001/below right,101/right,011/above}
\node[fill=MidnightBlue,circle,inner sep=2.1pt,label=\pos:{\scriptsize $\a$}] at (p\a) {};
\node[draw=BrickRed,line width=1pt,rectangle,rotate=0,inner sep=2.4pt,fill=BrickRed!15,label=above:{$111$}] at (p111) {};
\draw[->,thick,BrickRed] (5,3.25)--(3.8,3.25);
\node[anchor=west,align=left] at (5.15,3.25) {$a_1a_2a_3=1$ only here};
\node[anchor=west,align=left] at (5.15,1.95) {A linear choice $b=Ba$ would require\\[2pt]
$\displaystyle a^{\mathsf T}Ba=a_1a_2a_3$ at every vertex.};
\node[anchor=west,align=left] at (5.15,.43) {Sum over the cube in $\F_2$\\[3pt]
$\displaystyle\sum_a a^{\mathsf T}Ba=0\qquad
\sum_a a_1a_2a_3=1.$};
\end{tikzpicture}
\caption{The seven nonzero directions in the first three helper bits. A nonzero Pauli expectation constrains the shift $b$ in the other three bits. The nonlinear basis obeys the constraint. A stabilizer basis avoiding the eighth test would give a linear choice of $b$, contradicting parity.}\label{Stabilizer-loss:fig:cube}
\end{figure}

\section{Entropies as tests of Pauli expectations}\label{Stabilizer-loss:sec:pauli}
For $d$ elementary systems write $W=\F_p^d\oplus\F_p^d$. A label $z=(a,c)$ acts up to phase by
\[
          P_z|x\rangle=\exp(2\pi i c\cdot x/p)|x+a\rangle.
\]
Commutation is determined by the nondegenerate alternating form $c\cdot a'-c'\cdot a$. A stabilizer vector corresponds to a maximal isotropic subspace $L$ of dimension $d$, called a Lagrangian, and a joint choice of eigenvalues. Its nonzero Pauli expectations have precisely the labels of $L$. For $z\notin L$ a noncommuting stabilizer forces expectation zero. For $z\in L$ the modulus is one.

On a set of sites $X$ let $d_X$ count elementary systems and let $W_X$ denote their phase space. For a pure stabilizer input with Lagrangian $L_0$,
\begin{equation}\label{Stabilizer-loss:eq:rank}
                  S(X)=d_X-\dim(L_0\cap W_X).
\end{equation}
Indeed choose phases on a basis of the stabilizer to obtain commuting operators of order $p$ and extend by products. Their group average is the state projector. On taking a marginal only terms supported in $X$ survive. The resulting normalized projector has rank given by \eqref{Stabilizer-loss:eq:rank} in logarithmic units.

\begin{proposition}\label{Stabilizer-loss:prop:realize}
For each $d$ one can fix a single pure stabilizer input on $O_p(d^2)$ elementary systems, with a maximally mixed $d$-system helper, as follows. For every subspace $U_i\le W$ of dimension at most $d$ there is a bipartition $A_i:B_i$ of the remaining systems. The input and the partition given a basis of $U_i$ are computable in polynomial time. For every unit measurement vector $\xi$ the normalized residual state satisfies
\begin{equation}\label{Stabilizer-loss:eq:purity}
  p^{\lambda_{A_i}}\tr(\rho_{A_i}^2)
     =\sum_{z\in U_i}|\langle\xi,P_z\xi\rangle|^2 .
\end{equation}
It attains the cut bound precisely when all the nonidentity terms vanish. For a stabilizer vector with Lagrangian $L$ the loss is $\dim(L\cap U_i)$.
\end{proposition}
\begin{proof}\label{argument:Stabilizer-loss:prop:realize}
We construct a linear space of commuting labels. Its parameters are $z\in W$ and partial sums $r_{ij}\in\F_p$ for $1\le i,j\le 2d$, with $r_{i0}=0$ fixed. Put label $z$ on the helper and its image under $(a,c)\mapsto(a,-c)$ on a second block of $d$ systems. The pairings cancel. For each parameter add a separate system with that parameter as translation and zero phase. On further individual systems use the following translations, one system per expression, with zero phases. They record the values
\[
         r_{ij}-r_{i,j-1}-b z_j\quad (1\le i,j\le2d,\ b\in\F_p),
              \qquad r_{i,2d}\quad(1\le i\le2d).
\]
The parameter systems ensure injectivity. All pairings vanish. Purify the normalized projector for this space by adjoining systems. Explicitly the quotient of its orthogonal by the space has a symplectic basis. Pair the quotient with an auxiliary space of opposite form, lifting a basis to the orthogonal. The diagonal together with the original space is Lagrangian and its restriction supported entirely on the old systems is the original space. This construction uses only linear algebra and at most doubles the number of systems.

Write $U_i=\ker M$ for a $2d$ by $2d$ matrix, padding with zero rows. Put in $B_i$ all purifying systems, the final sums and the systems for the expressions with $b=M_{ij}$, using row and column positions of $M$. Put every other nonhelper system in $A_i$. Support inside $A_iv$ forces
\[
 r_{ij}=\sum_{k=1}^j M_{ik}z_k,\qquad Mz=0
\]
with the indices here referring to matrix rows and columns. Thus every $z\in U_i$ has a unique lift and nothing nonzero is supported in $A_i$ alone. No nonidentity label is supported on $v$ alone either. Therefore
\[
 S(v)=d,\qquad S(A_i)=d_{A_i},\qquad
 S(B_i)=S(A_iv)=d_{A_i}+d-\dim U_i .
\]
In particular $\lambda_{A_i}=d_{A_i}$. Write the surviving phased stabilizers on $A_iv$ as $R_z\otimes P_z$, where $z\in U_i$. Contract the marginal with $\xi$ and divide by its outcome probability $p^{-d}$. This gives
\[
                  p^{d_{A_i}}\rho_{A_i}=\sum_{z\in U_i}\langle\xi,P_z\xi\rangle R_z .
\]
The restrictions $R_z$ are distinct Pauli labels by the parameter systems. Orthogonality gives \eqref{Stabilizer-loss:eq:purity}. Uniform maximal entropy is equivalent to minimal purity. For a stabilizer vector the surviving terms form the commuting group indexed by $L\cap U_i$, with consistent phases. Its normalized projector gives the stated loss.
\end{proof}

\section{Eight bipartitions}\label{Stabilizer-loss:sec:small}
Split the six helper bits into two triples. Write a Pauli label as $(a,b;c,e)$ with shifts $a,b$ and phases $c,e$. Put
\[
 F(x)=(x_2x_3,x_3x_1,x_1x_2),\qquad
 |\xi\rangle=2^{-3/2}\sum_{x\in\F_2^3}|x,F(x)\rangle .
\]
A nonzero expectation requires $b=F(x+a)-F(x)$ for some $x$. Taking the scalar product with $a$ cancels every mixed term in characteristic two, giving
\begin{equation}\label{Stabilizer-loss:eq:cubic}
                         a\cdot b=a_1a_2a_3 .
\end{equation}
If $a=e=0$, the expectation is zero off the identity because a nonzero $b$ changes the second register and a nonzero pure $c$ averages to zero.

\begin{proof}[Proof of Theorem~\ref{Stabilizer-loss:th:eight}]\label{argument:Stabilizer-loss:th:eight}
Use Proposition~\ref{Stabilizer-loss:prop:realize} for the eight six-dimensional spaces
\begin{align*}
 U_0&=\{(0,b;c,0)\},\\
 U_\alpha&=\{(t\alpha,b;c,0):\ \alpha\cdot b=t(1+\alpha_1\alpha_2\alpha_3)\},
                   \qquad 0\ne\alpha\in\F_2^3 .
\end{align*}
All unspecified variables vary freely subject to the displayed equation. At $t=0$ the second space lies in $U_0$ on that slice, and at $t=1$ it violates \eqref{Stabilizer-loss:eq:cubic}. Thus $\xi$ passes all tests. Applying every phase on the first triple and every shift on the second gives an orthonormal basis. Different shifts have disjoint supports, and for equal shifts orthogonality is Fourier orthogonality. Pauli conjugation preserves the zero set.

A stabilizer vector passing the first test has $L\cap U_0=0$, so projection onto $(a,e)$ is an isomorphism on $L$. On setting $e=0$ we obtain $b=Ba$ for a linear $B$. The seven remaining tests would force \eqref{Stabilizer-loss:eq:cubic} for every $a$. Summing over the cube contradicts Figure~\ref{Stabilizer-loss:fig:cube}, since every quadratic monomial has even sum. Proposition~\ref{Stabilizer-loss:prop:realize} gives the claimed bit loss.
\end{proof}

\section{An upper bound for arbitrary inputs}\label{Stabilizer-loss:sec:upper}

Suppose first that the helper is maximally mixed. For one request choose the side $A$ for which $S(A)\le S(B)$ and put
\[
 U_A=\pi_v(L_0\cap W_{Av}),\qquad
 \dim U_A=d+S(A)-S(B)\le d .
\]
The dimension follows from \eqref{Stabilizer-loss:eq:rank} by taking the kernel of the projection. A stabilizer measurement with Lagrangian $L$ loses exactly $\dim(U_A\cap L)$ units. Indeed the surviving terms in the marginal on $A$ are the old labels on $Av$ with helper component in $L$. They restrict injectively to $A$ since no stabilizer is supported on the helper alone. Their dimension is $\dim(L_0\cap W_A)+\dim(U_A\cap L)$, and they are isotropic on $A$ because the helper components commute. The loss is independent of the eigenvalues.

If the helper has a local stabilizer, extend a basis of it to a symplectic basis of the helper space. In those coordinates the corresponding systems are in pure stabilizer factors, and the remaining helper is maximally mixed. Indeed the local commuting generators can be taken as coordinate phases, whose fixed eigenvalues fix those coordinates. All other stabilizers commute with them and their components there can be cleared. One may include these generators in the chosen measurement and work on the remaining quotient. The original cut entropies are unchanged.

\begin{proposition}\label{Stabilizer-loss:prop:count}
For $m$ requests some stabilizer basis has loss less than $j$ whenever the positive integer $j$ satisfies
\[
              m C_p p^{-j(j+1)/2}<1,\qquad
              C_p=\prod_{i\ge1}(1-p^{-i})^{-1}.
\]
\end{proposition}
\begin{proof}\label{argument:Stabilizer-loss:prop:count}
Take a uniform Lagrangian in dimension $2d$ after local compression. A subspace of dimension at most $d$ contains at most $C_p p^{j(d-j)}$ subspaces of dimension $j\le d$, by counting ordered bases. A fixed isotropic $j$-space lies in the random Lagrangian with probability
\[
                      \prod_{i=0}^{j-1}(p^{d-i}+1)^{-1}.
\]
For a line this follows by symmetry and counting its nonzero vectors. Conditional on containment, the quotient by the line in its orthogonal has a uniform Lagrangian. Iteration proves the formula. Nonisotropic subspaces have probability zero. Two union bounds prove the assertion, with $j>d$ immediate.
\end{proof}

\section{A polynomial identity in every prime characteristic}\label{Stabilizer-loss:sec:poly}
Set
\[
 l=2p-1,\qquad b_0=\binom lp,\qquad d_0=l+b_0,\qquad
 F(x)_S=\prod_{i\in S}x_i\quad(|S|=p).
\]
Here $x\in\F_p^l$ and $S\subseteq\{1,\ldots,l\}$. Take the $d_0$-system state
\[
                |\xi_p\rangle=p^{-l/2}\sum_x |x,F(x)\rangle .
\]
As before, phases on the first block and translations of the second give an orthonormal basis with the same Pauli support. By support we mean the set of labels whose Pauli expectations are nonzero.

\begin{lemma}\label{Stabilizer-loss:lem:monomial}
For $a,x\in\F_p^l$ one has
\begin{equation}\label{Stabilizer-loss:eq:poly}
 \sum_{|S|=p}\left(\prod_{i\notin S}a_i\right)
         \big(F(x+a)_S-F(x)_S\big)=\prod_{i=1}^l a_i .
\end{equation}
Consequently on the support, replacing the difference in parentheses by the second shift $b_S$ preserves the equality.
\end{lemma}
\begin{proof}\label{argument:Stabilizer-loss:lem:monomial}
A monomial using $j$ of the $x$ variables for $0\le j<p$ occurs with coefficient $\binom{2p-1-j}{p-j}$, after extracting the product of the remaining $a$ variables. For $j>0$ the numerator in the falling factorial contains $p$ and the denominator is prime to $p$. For $j=0$ the coefficient is one modulo $p$, by taking degree $p$ in $(1+z)^p(1+z)^{p-1}$. Terms of degree $p$ cancel. Nonzero expectation requires an overlap of the two translated graphs, giving the last assertion.
\end{proof}

\section{Collective measurements and stabilizer fidelity}\label{Stabilizer-loss:sec:collective}

Put $d=r d_0$ and take $r$ copies of $\xi_p$. Let $\mathcal S$ denote the Pauli support of their product. A collective stabilizer vector may have a Lagrangian which mixes the copies. We show that every subspace of dimension $d$, including every such Lagrangian, contains a large subspace missing $\mathcal S$ off zero.

\begin{proposition}\label{Stabilizer-loss:prop:avoid}
Put
\[
 \beta_p=\log_p\frac{p^l}{p^l-(p-1)^l},\qquad
 h=\lfloor\beta_p r/2\rfloor .
\]
Every $d$-dimensional linear subspace $L\le\F_p^{2d}$ contains an $h$-space $U$ such that $U\cap\mathcal S=\{0\}$.
\end{proposition}
\begin{proof}\label{argument:Stabilizer-loss:prop:avoid}
Set all second phase coordinates $e$ to zero. Their number is $rb_0$, so the intersection with $L$ contains a space $H$ of dimension $rl$. Project $H$ onto its first shifts $a=(a_1,\ldots,a_r)$ with $a_i\in\F_p^l$. Denote the image by $A$ and the kernel by $K$. Every nonzero vector of $K$ misses $\mathcal S$. Indeed with $a=e=0$ a nonzero second shift gives disjoint graphs and otherwise a nontrivial first phase has mean zero.

Choose a linear section on $A$. Extend its second shift to a linear map $B$ defined on all $rl$ first coordinates. To cover all lifts, we must also control changes in the second shift by elements of $K$. We do this by first working only with the section, and separately using the kernel.

For a point of the section to lie in $\mathcal S$, Lemma~\ref{Stabilizer-loss:lem:monomial} requires
\begin{equation}\label{Stabilizer-loss:eq:blocks}
 \prod_{j=1}^l a_{ij}
 = \sum_{|S|=p}\left(\prod_{j\notin S}a_{ij}\right)(Ba)_{i,S},
                         \qquad 1\le i\le r .
\end{equation}
The right sides have total degree at most $p<l$, regardless of mixing between blocks. The number of solutions in the full space is at most
\begin{equation}\label{Stabilizer-loss:eq:count}
                  \big(p^l-(p-1)^l\big)^r=p^{rl-\beta_p r}.
\end{equation}
Indeed every function on the solution set is represented by a polynomial by finite interpolation. Reduce exponents using $z^p=z$ and replace any multiple of a left monomial by the corresponding right side. Every replacement strictly decreases total degree. In each block at least one exponent of a surviving monomial is zero, giving the stated dimension bound.

If $\dim K\ge h$, take an $h$-space in $K$. Otherwise $\dim A\ge rl-h+1$. Among its first shifts the nonzero solutions of \eqref{Stabilizer-loss:eq:blocks} number less than $p^{rl-2h}$. A uniform linear map from $A$ to $\F_p^{rl-2h}$ kills each such nonzero shift with probability $p^{-(rl-2h)}$. Thus some kernel avoids all of them, and has dimension at least $h$. Lift an $h$-space in this kernel by the chosen section. Its nonzero elements all miss $\mathcal S$. Keeping the section fixed is essential since another lift could change the second shift.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Stabilizer-loss:th:main}]\label{argument:Stabilizer-loss:th:main}
Proposition~\ref{Stabilizer-loss:prop:count} proves the upper estimate. For the lower estimate use Proposition~\ref{Stabilizer-loss:prop:realize} with the list of all isotropic $h$-spaces $U$ satisfying $U\cap\mathcal S=\{0\}$. This list is finite and can be constructed by enumerating bases and evaluating finite sums of $p$th roots of unity. The product basis from Section~\ref{Stabilizer-loss:sec:poly} passes every test. For any stabilizer vector, Proposition~\ref{Stabilizer-loss:prop:avoid} puts one entire listed space in its Lagrangian. That request loses $h$ units. The listed space is isotropic since it lies in a Lagrangian. Since there are at most $p^{2dh}$ ordered lists of $h$ vectors, we may take $r$ a sufficiently small constant times $\sqrt{\log_p m}$ rounded down. Then $p^{2dh}\le m$ and $h=\Omega_p(\sqrt{\log_p m})$ for all sufficiently large $m$.

There are at most $2^N$ distinct bipartitions when the input has at most $N$ elementary systems, so Proposition~\ref{Stabilizer-loss:prop:count} gives the upper bound $O_p(\sqrt N)$. For the lower bound choose $r$ a small constant times $\sqrt N$ rounded down. Proposition~\ref{Stabilizer-loss:prop:realize} fits all the requests on $O_p(r^2)$ elementary systems simultaneously.

Let $\eta$ attain every cut bound, and let $\sigma$ be any stabilizer vector. Choose a listed $U$ in the Lagrangian of $\sigma$. All its nonzero Pauli expectations in $\eta$ vanish by \eqref{Stabilizer-loss:eq:purity}. The projection onto the simultaneous eigenspace of $U$ containing $\sigma$ is the average of its Paulis with the appropriate phases. It has expectation $p^{-h}$ in $\eta$. Therefore
\[
                           |\langle\sigma,\eta\rangle|^2\le p^{-h}.
\]
\end{proof}

\begin{corollary}\label{Stabilizer-loss:cor:extent}
For the same inputs every optimal unit measurement vector has stabilizer extent at least $p^h$. Moreover some request for each stabilizer vector has Schmidt rank smaller than the optimum by a factor at least $p^h$.
\end{corollary}
\begin{proof}\label{argument:Stabilizer-loss:cor:extent}
For any stabilizer expansion $\eta=\sum c_i\sigma_i$, taking its inner product with $\eta$ gives $1\le p^{-h/2}\sum|c_i|$. Minimize the squared coefficient sum $(\sum|c_i|)^2$ as in \cite{BBC}. The Schmidt-rank assertion follows from flatness of the stabilizer output and the loss bound.
\end{proof}

\section{A constant gap for unrestricted measurements}\label{Stabilizer-loss:sec:complexity}\label{argument:Stabilizer-loss:th:hard}

We prove Theorem~\ref{Stabilizer-loss:th:hard}. We use the gap for the maximum $3$-colourable subgraph problem from Guruswami and Sinop \cite[Theorem 2.1]{GS}. For some fixed $\gamma>0$ it is NP-hard to distinguish a $3$-colourable graph from one on which every $3$-colouring leaves at least a $\gamma$ fraction of the edge weight monochromatic. Normalize the nonnegative weights to sum to one. We give the orthogonality argument over $\mathbb C$ explicitly. For earlier reductions from colouring to orthogonal representations see Peeters \cite{Peeters}.

\subsection{One test per edge}
Let $Q=p^a\ge3$, with $a$ minimal. We first encode a graph $H$ on $n$ vertices using the input of Proposition~\ref{Stabilizer-loss:prop:realize} for $d=n+a$. Use coordinates $(x,y)\in\F_p^n\times\F_p^a$. With $e_i$ the coordinate vectors take the subspaces
\[
 U_*=\{(0,0;c,b)\},\qquad
 U_{ij}=\{(t(e_i-e_j),0;c,0):t\in\F_p,\ c\in\F_p^n\}
\]
for every edge $ij$ of $H$. The dimensions are $n+a$ and $n+1$. A proper $Q$-colouring gives a linear map $C:\F_p^n\to\F_p^a$ whose $i$th column is the colour of $i$. The graph of the symmetric matrix
\[
                         \begin{pmatrix}0&C^{\mathsf T}\\ C&0\end{pmatrix}
\]
from shifts to phases is a Lagrangian disjoint off zero from every listed space. Thus one stabilizer basis has zero loss.

For a general unit vector $\xi$, let $\Delta_U$ denote the entropy loss for the request obtained from $U$. Let $E_U$ keep just the Pauli coefficients with labels in $U$. This is a positive trace-preserving map, since it averages conjugations by labels in $U^\perp$. With $\tau=|\xi\rangle\langle\xi|$,
\begin{equation}\label{Stabilizer-loss:eq:distance}
 \|E_U(\tau)-I/p^d\|_1
   =\|\rho_A-I/p^{d_A}\|_1\le\sqrt{2(\ln p)\Delta_U}.
\end{equation}
Indeed $P_z^*\mapsto R_z$ extends linearly to a unital $*$-anti-isomorphism of the two spanned algebras preserving normalized trace. If $P_zP_w=\mu P_{z+w}$ then $R_z R_w=\mu^{-1}R_{z+w}$ because the phased tensor products form a group. This proves the assertion on products in reversed order, and unitarity gives the adjoints. Both normalized traces vanish on nonidentity basis elements. The map sends $p^d E_U(\tau)$ to $p^{d_A}\rho_A$ by the expansion in Proposition~\ref{Stabilizer-loss:prop:realize}. It preserves normalized traces of absolute values by spectral calculus. The inequality is Pinsker's inequality against the maximally mixed state, or its classical version on the eigenvalues.

Write $\xi=\sum_x |x\rangle v_x$ with $v_x\in\mathbb C^Q$, and put $f_x=\|v_x\|^2$. Let $w_x$ be its unit direction, arbitrary at zero. Set $\delta_U=\sqrt{2(\ln p)\Delta_U}$. The test $U_*$ dephases both registers, so $\sum_x|f_x-p^{-n}|\le\delta_*$. For $g=e_i-e_j$ the edge test gives
\[
                         \sum_x|\langle v_{x+g},v_x\rangle|\le\delta_{ij}.
\]
To see this, trace out $y$ in \eqref{Stabilizer-loss:eq:distance} for the edge test. The retained shifts are the multiples of $g$ and all first phases are retained. Hence the entries from $x$ to $x+g$ are unchanged, and the uniform matrix has zero there. Pairing with a shift carrying the appropriate unit phases bounds the sum by the trace norm. Since $\sqrt{f_x f_{x+g}}\ge\min(f_x,f_{x+g})$, for uniform $t$ we obtain
\begin{equation}\label{Stabilizer-loss:eq:round}
 \mathbb E_t|\langle w_{t+e_i},w_{t+e_j}\rangle|
                 \le\delta_{ij}+2\delta_* .
\end{equation}
All vertices use the same random translate.

\subsection{Rounding to three colours}
From the original graph build $H$ with a reference clique of $Q$ vertices. Keep the original vertices and edges. Join every original and auxiliary vertex to the last $Q-3$ reference vertices. For each original edge $xy$ and each $i=1,2,3$ add a pair of adjacent auxiliary vertices $u_i,v_i$, both adjacent to reference $i$, and add $xu_i,yv_i$. Each edge uses its own auxiliaries. A proper three-colouring extends to a proper $Q$-colouring. For each pair assign the two colours other than $i$ in the order avoiding the respective endpoint colours. This is possible because the endpoints differ.

For each original edge consider the fixed finite graph consisting of its two endpoints, the clique, its six auxiliaries and all the indicated edges among them. In any representation by unit vectors in $\mathbb C^Q$ orthogonal on edges, the reference vectors are an orthonormal basis. The endpoints lie in the first three dimensions. In the plane omitting coordinate $i$ there, $u_i,v_i$ form an orthonormal basis. The projections of $x,y$ into the plane are respectively orthogonal to $u_i,v_i$, hence to one another. Since $x,y$ are orthogonal, their $i$th coordinates have zero product after conjugating the first. The endpoints have disjoint supports in these three coordinates.

Assign each original vertex the index of its largest absolute inner product with the first three reference vectors, breaking ties consistently. There exists $\epsilon_Q>0$ such that a monochromatic edge requires a sum of absolute edge inner products in its finite graph at least $\epsilon_Q$. Otherwise compactness gives a limiting orthogonal representation with one common maximizing index at both endpoints, passing to a subsequence with this index fixed. Both maxima are at least $1/\sqrt3$ in the limit, contradicting disjointness.

Give the request $U_*$ probability $1/2$. For the other half sample an original edge by weight, then an edge uniformly from its finite graph, and take the associated request. Let $\overline\Delta$ be the resulting mean loss. In the soundness case every translate in \eqref{Stabilizer-loss:eq:round} has at least weight $\gamma$ of monochromatic original edges. If each finite graph has $b_Q$ edges, averaging \eqref{Stabilizer-loss:eq:round} and using Cauchy--Schwarz gives
\[
   \epsilon_Q\gamma\le b_Q\big(\mathbb E_{ij}\delta_{ij}+2\delta_*\big)
                 \le 6b_Q\sqrt{(\ln p)\overline\Delta},
\]
where the expectation on the right is conditional on selecting an edge test. This gives a positive constant lower bound for every unit vector, hence also after averaging any rank-one measurement outcomes. Completeness follows from the stabilizer basis constructed above. All matrices, requests and weights have polynomial descriptions. Finally a Lagrangian basis is a polynomial certificate for the stabilizer decision problem. Isotropy, dimension and the output entropies are checked by elimination, quotienting by any local measurement stabilizers shared with the input. This proves Theorem~\ref{Stabilizer-loss:th:hard}.

\begin{research}\label{question-4}
For fixed $p$, what is the limit superior of $D_p(m)/\sqrt{2\log_p m}$ as $m$ tends to infinity? Proposition~\ref{Stabilizer-loss:prop:count} gives the upper bound one.
\end{research}
\endgroup
\par\medskip

\par\Needspace{7\baselineskip}

\end{document}